\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1.04in]{geometry}
\usepackage{amsmath,amssymb,mathtools,amsthm}
\usepackage{aliascnt}
\usepackage{mathrsfs}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{url}
\usepackage{hyperref}
\usepackage[capitalize,noabbrev]{cleveref}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!45!black,
  citecolor=green!35!black,
  urlcolor=blue!55!black,
  pdftitle={Relative Exponential Periods on Polynomial Chains: Algebraic Independence over Fixed Boundary Fields},
  pdfauthor={Christopher D. Long; Antoine-Auguste Le Blanc},
  pdfsubject={Relative exponential periods, polynomial chains, Fourier--Laplace transform, actual boundary systems, algebraic independence, algebraic specialization},
  pdfkeywords={exponential period, polynomial chain, Fourier--Laplace transform, differential Galois group, relative exactness, E-function, Kontsevich--Zagier}
}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]

\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}

\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}

\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}

\theoremstyle{definition}
\newaliascnt{definition}{theorem}
\newtheorem{definition}[definition]{Definition}
\aliascntresetthe{definition}

\newaliascnt{example}{theorem}
\newtheorem{example}[example]{Example}
\aliascntresetthe{example}

\theoremstyle{remark}
\newaliascnt{remark}{theorem}
\newtheorem{remark}[remark]{Remark}
\aliascntresetthe{remark}

\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Qbar}{\overline{\mathbb Q}}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\Span}{\operatorname{span}}
\newcommand{\trdeg}{\operatorname{trdeg}}

\newcommand{\ord}{\operatorname{ord}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}

\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Lie}{\operatorname{Lie}}

\newcommand{\SL}{\operatorname{SL}}
\newcommand{\GL}{\operatorname{GL}}

\newcommand{\rank}{\operatorname{rank}}

\newcommand{\Vcal}{\mathcal V}
\newcommand{\dd}{\,d}

\title{Relative Exponential Periods on Polynomial Chains:\\
Algebraic Independence over Fixed Boundary Fields}
\author{Christopher D. Long \and Antoine-Auguste Le Blanc\thanks{Le Blanc cryptographic author identifier: \texttt{b6048125\allowbreak{}30b3535b\allowbreak{}23d6dbb0\allowbreak{}f5abe32d\allowbreak{}1ed1a9de\allowbreak{}35fb4f7d\allowbreak{}04d62cff\allowbreak{}08ea19c8}}}
\date{December 2026}

\newcommand{\Hq}{H_q^2}
\newcommand{\M}{\mathscr M}
\newcommand{\Ncal}{\mathcal N}
\newcommand{\Tcal}{\mathcal T}
\newcommand{\A}{\mathbb A}

\newcommand{\PGL}{\operatorname{PGL}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\Bcal}{\mathcal B}

\begin{document}
\maketitle

\begin{center}
\small
\texttt{galizur@gmail.com}
\end{center}

\begin{abstract}
We construct rational differential systems for compact polynomial-chain
exponential integrals, with polynomial twisted de Rham representatives and
literal Stokes forcing from fixed faces. For real algebraic phases of coprime
weighted type, irreducibility and actual-chain detection give linear
comparison modulo the boundary span, and scalar transcendence at every
nonzero algebraic parameter. No critical-difference separation or boundary
field disjointness is needed for this first conclusion. Detection is supplied
by a saddle, a continued density germ, or a strict interior extremum on a
positive domain, including an extremum of value zero.

With separated ordered critical-value differences and adjoint boundary
disjointness, the $(a-1)(b-1)$ monomial moments are algebraically independent
over the fixed-face field, both functionally and at every nonzero algebraic
parameter. Finite root separation replaces rational independence and holds
on a nonempty Zariski-open subset of the full weighted coefficient family.
Spectral and rank tests certify boundary disjointness. Every polynomial
amplitude has a unique Laurent Stokes remainder; its specialized vanishing
characterizes membership in the boundary span at the linear level and
algebraicity over the boundary field at the stronger level.

The proof uses Picard--Lefschetz geometry, Fourier irreducibility, a
separated-root differential-Galois argument, and stable lattices. We retain
the elliptic and rank-six triangles and add a directly proved noncoprime
rank-three example with phase $x^4+y^2+x$. All boundary fields use only the
specified faces. For the rank-six phase, a triangle and a rational rectangle
give twelve moments algebraically independent over their combined boundary
field, also at every nonzero algebraic scale.
For selected rational moments we give effective linear and polynomial
measures with the exponents of Chudnovsky, Fischler and Rivoal. For the
elliptic triangle at one we give an explicit all-height constant at exponent
$5/2$ and determine the exact normalized minimum through height $10^{100}$.
\end{abstract}

\tableofcontents

\section{Introduction and two levels of comparison}\label{sec:intro}
We study actual compact integrals and their polynomial Stokes certificates,
not an unspecified completion of a formal period algebra. The general
boundary construction leads to two distinct conclusions: linear comparison
modulo the actual boundary span, and algebraic independence over its fraction
field under additional hypotheses. Keeping these conclusions separate makes
both the weaker assumptions and the stronger conclusion explicit. The
elliptic, rank-six, and noncoprime rank-three triangles are worked applications.

The algebraic changes of variables, linearity, and twisted Stokes identities
used here belong to the exponential Kontsevich--Zagier framework
\cite{KontsevichZagier,CommelinHabeggerHuber}. The conclusions below concern
one actual column over its fixed boundary field. They do not assert a
presentation of all formal exponential-period relations. The functional and
numerical independence proofs do not use the companion formal-comparison
theorems or Paper IV. Papers~I--III \cite{PaperI,PaperII,PaperIII} concern
the affine-line theory; the present paper supplies a separate
two-dimensional comparison with explicit geometric hypotheses.

\paragraph{Structure and previous version.}
Section~\ref{sec:boundary-construction} constructs actual systems and their
$E$-function coordinates. Section~\ref{sec:linear} gives the linear criterion;
Section~\ref{sec:criterion} upgrades to boundary-field independence. Later
sections prove irreducibility, root separation, boundary certificates, and
actual detection, then specialize at every nonzero algebraic parameter.
Section~\ref{sec:root-locus} proves the precise Zariski-open phase statement;
the real-geometric chain conditions are not part of that assertion. Section~\ref{sec:elliptic-example}
retains the explicit continuation needed for the original triangle.
The pre-integration version \cite{PaperVPrevious}, including its separate
observable-Lefschetz, Hodge, face-lattice, and multicolumn discussions, is
archived unchanged. Those additional discussions are not inputs to the
proof here. The earlier unrestricted endpoint-complete claim remains
withdrawn; it is not restored by this theorem.

\paragraph{Revision.} The October 2026 two-level revision adds linear
comparison without root or boundary separation, the positive-domain extremum
detector, finite root separation and its Zariski-open locus, and the noncoprime
rank-three application. It retains the 6 October single-chain proof and both
of its examples. The November revision adds the quantitative consequence
in Section~\ref{sec:quantitative} and updates the literature comparison.
The original manuscript was dated September 2026; the displayed date is
the date of this revision, and the author list is unchanged.
The factorial-moment applications are developed separately in Paper~VI
\cite{PaperVI}; the present proofs do not depend on that paper.

Throughout $k=\Qbar$, $k_\R=k\cap\R$, $F_0=k(z)$, $F=\C(z)$.

\begin{definition}[Polynomial two-chain]\label{def:polynomial-chain}
A polynomial two-chain over $k_\R$ is a finite sum
\[
 D=\sum_{\ell=1}^N a_\ell(\Phi_\ell)_*[0,1]^2,
 \qquad a_\ell\in k,\quad
 \Phi_\ell\in k_\R[u,v]^2,
\]
with the standard orientation on each square.  The restrictions of the
$\Phi_\ell$ to the oriented edges of the squares are the \emph{faces} of
$D$; $|\partial D|$ denotes the union of their images in $\R^2$.
Cancellations between coincident oriented faces are allowed.
\end{definition}

For a polynomial phase $q$ and a polynomial two-chain $D$, put
\[
 I_D(\omega)(z)=\int_D e^{zq}\omega,\qquad d_z=d+z\,dq\wedge,\qquad
 \Hq=\Omega^2_{F_0[x,y]/F_0}/d_z\Omega^1_{F_0[x,y]/F_0}.
\]
$K_{\partial,0}$ is the differential field over $F_0$ generated by the
polynomial-amplitude integrals over the fixed faces of $D$ and the
exponentials at their endpoints; $K_\partial=\C K_{\partial,0}$;
$K_{\partial,\xi}$ is the field generated over $k$ by the values at $\xi$.
For a face $e$ with parametrization
$\phi_e:[a_e,b_e]\to\R^2$ put $p_e=q\circ\phi_e$ and
$d_e=\deg p_e$.

\begin{definition}[The class $(W)$]\label{def:W}
Fix coprime integers $a,b\ge2$ and give $x,y$ the weights $\wt(x)=b$,
$\wt(y)=a$. A phase is of class $(W)$ if
\[
 q=\alpha x^a+\beta y^b+q_<,\qquad \alpha\beta\ne0,\qquad
 q_<\in k_\R[x,y]\ \text{of weighted degree}<ab,
\]
with $\alpha,\beta\in k_\R$. Put $\mu=(a-1)(b-1)$ and
$B=\{x^iy^j:0\le i\le a-2,\ 0\le j\le b-2\}$.
\end{definition}

The elliptic phase $y^2-x^3+3x$ is of class $(W)$ with $(a,b)=(3,2)$, $\mu=2$.

\begin{definition}[Chain multiplicity]\label{def:chain-multiplicity}
Let $D=\sum_\ell a_\ell(\Phi_\ell)_*[0,1]^2$ be a polynomial
two-chain.  For $P\notin|\partial D|$ define
\[
 m_D(P)=\sum_\ell a_\ell\,
 \deg(\Phi_\ell,(0,1)^2,P),
\]
where the last factor is the Brouwer degree.  Thus $m_D$ is a compactly
supported, locally constant $k$-valued function on
$\R^2\setminus|\partial D|$.  We call $m_D(P)$ the
\emph{multiplicity of $D$ at $P$}.  This definition includes
non-injective parametrizations.
\end{definition}

\begin{lemma}[Phase densities]\label{lem:phase-density}
Let $q\in k_\R[x,y]$ have finite critical locus, let $D$ be a polynomial
two-chain over $k_\R$, and let $r\in k[x,y]$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item There is a compactly supported $L^1$ function
$\rho_{D,r}:\R\to\C$, unique almost everywhere, such that
\[
 I_D(r\,dx\wedge dy)(z)
 =\int_\R e^{zt}\rho_{D,r}(t)\,dt.
\]
At every regular value $t$ it has the coarea representative
\[
 \rho_{D,r}(t)=
 \int_{q^{-1}(t)}
 \frac{m_D(x,y)r(x,y)}{\|\nabla q(x,y)\|}
 \,d\mathcal H^1.
\]
On an interval containing no critical value of $q$, no critical value
of a face phase $p_e$ on its parameter interval, and no vertex value,
this representative is real analytic; its germ therefore has a
holomorphic complexification.
\item For a face moment
\[
 J_{e,h}(z)=\int_{a_e}^{b_e}h(s)e^{zp_e(s)}\,ds,
 \qquad h\in k[s],
\]
and an interval avoiding the critical values and endpoint values of
$p_e$, the inverse-Laplace density is algebraic over $\C(t)$.  More
precisely, after splitting into monotone inverse branches $s_j(t)$ it is
\[
 \rho_{e,h}(t)=
 \sum_j \frac{h(s_j(t))}{|p_e'(s_j(t))|}
 =\sum_j \varepsilon_j\,
   \frac{h(s_j(t))}{p_e'(s_j(t))},
 \qquad \varepsilon_j\in\{\pm1\}.
\]
Endpoint exponentials (and the constant function $1$) are Dirac point
masses at their phase values.
\end{enumerate}
\end{lemma}
\begin{proof}
For each summand of $D$, the degree formula for a map of the square gives
\[
 \int_D r e^{zq}\,dx\,dy
 =\int_{\R^2}m_D(x,y)r(x,y)e^{zq(x,y)}\,dx\,dy.
\]
This also proves directly that non-injective parametrizations are counted
with their signed local degrees.  Since $m_D$ has compact support, the
coarea formula applied to $q$ gives (a), including $L^1$-integrability.
Away from the stated exceptional values, the implicit-function theorem
makes the regular level arcs and their intersections with the polynomial
faces vary real analytically.  Splitting the compact support into the
finitely many resulting analytic pieces and integrating in analytic
coordinates gives the asserted real-analytic representative.

For (b), split $[a_e,b_e]$ into monotonicity intervals for $p_e$.
Ordinary one-variable change of variables gives the displayed formula.
Each inverse branch $s_j(t)$ is algebraic, and the sign of $p_e'$ is
constant on the branch, so the density is algebraic.  A value supported
at an endpoint is the stated Dirac mass.
\end{proof}

Whenever we speak below of the density germ of
$I_D(r\,dx\wedge dy)$, we mean the analytic germ of the representative
in Lemma~\ref{lem:phase-density}(a).

\paragraph{Hypotheses.} Let $q$ be of class $(W)$ and let $D$ be a
polynomial two-chain over $k_\R$ in the sense of
Definition~\ref{def:polynomial-chain}.  This arithmetic restriction is
used in (iii).
\begin{enumerate}[label=\textup{(\Alph*)},leftmargin=2.6em]
\item[(M)] \emph{Morse.} $q$ has $\mu$ distinct critical values
 $c_1,\dots,c_\mu$ (equivalently: all critical points are nondegenerate with
 distinct values).
\item[(R)] \emph{Separated root weights.} All ordered differences
 $c_i-c_j$, $i\ne j$, are distinct: equality $c_i-c_j=c_k-c_l$ with
 $i\ne j$ and $k\ne l$ implies $(i,j)=(k,l)$.
\item[(F)] \emph{Faces.} For every face $e$ with $d_e\ge2$, the set
 $\{c_i-c_j:i\ne j\}$ is not contained in
 $\{u-v: u,v\ \text{critical values of }p_e\}$.
\item[(S)] \emph{Saddle.} Some real critical point $P_0$ of $q$ with
 $\det\operatorname{Hess}q(P_0)<0$ lies off the image of $\partial D$, the
 multiplicity $w:=m_D(P_0)$ is nonzero, and $c:=q(P_0)$ is neither the
 value of $q$ at a vertex of $D$ nor a critical value of any $p_e$ on its
 parameter interval.
\item[(E)] \emph{Extremum.} $D$ represents the usual positive area measure
 on the closure of a bounded real domain with nonempty interior, and
 \[
 \min_D q<\min_{|\partial D|}q
 \quad\text{or}\quad
 \max_D q>\max_{|\partial D|}q.
 \]
 Here $|\partial D|$ is the union of all specified face images, including
 any internal faces in the chosen presentation. This condition is not
 asserted for arbitrary signed or complex chains.
\end{enumerate}
The older condition (Q), rational independence of
$c_2-c_1,\ldots,c_\mu-c_1$, implies (R); it is no longer assumed.
For $\mu=2$, (R) is automatic.

Let $\Bcal=(B_j)_j$ be the finite closed vector of reduced fixed-face moments,
endpoint exponentials, and $1$ supplied by
Theorem~\ref{thm:boundary-system}. Set
\[
 \Ncal=\sum_j F B_j,\qquad
 \Vcal_{\partial,\xi}=\sum_j k B_j(\xi).
\]
The latter is a vector space, not the field $K_{\partial,\xi}$.

\begin{theorem}[Linear single-chain comparison]\label{thm:linear}
Let $q$ satisfy (W),(M), and let the polynomial two-chain $D$ over
$k_\R$ satisfy (S), (S$^*$) below, or (E).
Write $M_m=I_D(m\,dx\wedge dy)$ for $m\in B$.
Integration induces an injective differential map
$\Hq\otimes_{F_0}F\longrightarrow\M/\Ncal$.
For every $\xi\in k^\times$,
\[
 \sum_{m\in B}\lambda_m M_m(\xi)\in\Vcal_{\partial,\xi},
 \quad\lambda_m\in k
 \quad\Longrightarrow\quad \lambda_m=0\ \text{for all }m.
\]
For $r\in k[x,y]$, let $a_{r,m}$ be the unique Laurent Stokes remainder
coefficients of Lemma~\ref{lem:normal}. Then
\begin{align*}
 I_D(r\,dx\wedge dy)(\xi)\in\Vcal_{\partial,\xi}
 &\Longleftrightarrow a_{r,m}(\xi)=0\quad\text{for every }m\in B\\
 &\Longleftrightarrow
 r\,dx\wedge dy\in(d+\xi\,dq\wedge)\Omega^1_{k[x,y]/k}.
\end{align*}
In particular every nonzero $r\in\Span_k B$ has a transcendental integral
at every nonzero algebraic parameter. Neither (R), (Q), nor (F) is required.
\end{theorem}

\begin{remark}\label{rem:two-levels}
For a general polynomial amplitude, the specialized remainder may vanish.
That puts its integral in the boundary span; the boundary term need not be
zero. A nonzero remainder gives transcendence over $k$, not necessarily over
the boundary field. The following theorem has that stronger conclusion.
\end{remark}

\begin{theorem}[Single-chain comparison]\label{thm:main}
Let $q$ be of class $(W)$ satisfying \textup{(M),(R)}, and let $D$
be a polynomial two-chain over $k_\R$ satisfying one of
\textup{(S),(S$^*$),(E)}. Assume \textup{(F)}, or the intrinsic adjoint
exclusion described in Corollary~\ref{cor:boundary-tests}; its rank test also
suffices. Put
$M_m=I_D(m\dd x\wedge dy)$ for $m\in B$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em]
\item The classes of $m\,dx\wedge dy$, $m\in B$, form an $F_0$-basis of $\Hq$,
 and a $k[z,z^{-1}]$-basis of the lattice of polynomial forms. Every
 $r\in k[x,y]$ has a unique remainder and a polynomial Stokes certificate
 \[
  r=\sum_{m\in B}a_{r,m}(z)\,m+L_xP_r+L_yQ_r,\qquad a_{r,m}\in k[z^{-1}],\quad
  P_r,Q_r\in z^{-1}k[z^{-1}][x,y],
 \]
 with $L_x=\partial_x+zq_x$, $L_y=\partial_y+zq_y$.
\item The $\mu$ functions $M_m$ are algebraically independent over $K_\partial$.
\item For every $\xi\in k^\times$ the $\mu$ numbers $M_m(\xi)$ are algebraically
 independent over $K_{\partial,\xi}$.
\item For $r\in k[x,y]$ and $\xi\in k^\times$, the value $I_D(r\dd x\wedge dy)(\xi)$
 is algebraic over $K_{\partial,\xi}$ iff it lies in $K_{\partial,\xi}$ iff
 $r\,dx\wedge dy\in(d+\xi\,dq\wedge)\Omega^1_{k[x,y]/k}$.
\end{enumerate}
\end{theorem}

\begin{remark}[The continuation alternative]\label{rem:Sstar}
The saddle detector in Lemma~\ref{lem:saddle} may be replaced by:
\begin{enumerate}[leftmargin=2.6em]
\item[(S$^*$)] on some interval $e_0\subset\R$ free of critical values of $q$
 and of the $p_e$, of vertex values and of $0$, the density germ
 $\rho=\rho_{D,1}$ of $I_D(dx\wedge dy)$ from
 Lemma~\ref{lem:phase-density} continues analytically along a path to a punctured
 neighbourhood of some $c_i$, where its variation around $c_i$ is a nonzero
 constant multiple of the vanishing period $\int_{\nu_i(t)}dx\wedge dy/dq$.
\end{enumerate}
Lemma~\ref{lem:elliptic-continuation} verifies $(S^*)$ for the original
elliptic triangle: its saddle $(1,0)$ lies outside the triangle, so (S)
itself fails. Section~\ref{sec:elliptic-example} verifies (F) and derives
its functional and numerical comparison from Theorem~\ref{thm:main}.
\end{remark}

\begin{corollary}[Polygons]\label{cor:polygon}
Let $\min(a,b)\ge3$, let $q$ be of class $(W)$ with \textup{(M)}, \textup{(R)},
and let $D$ be a real polygonal chain (all faces straight segments) with vertices
in $k_\R^2$. Then \textup{(F)} holds automatically. If moreover the coefficients
of $q$ and the vertices lie in a field $k_0\subset k_\R$ over which
$[k_0(c_i):k_0]\ge\max(a,b)$ for all $i$, then \textup{(S)} holds as soon as some
real saddle of $q$ lies in the interior of $D$ with nonzero multiplicity.
\end{corollary}
\begin{proof}
A straight face has $d_e\le\max(a,b)$, so $p_e$ has at most $\max(a,b)-1<\mu$
critical values and at most $(\mu-1)(\mu-2)<\mu(\mu-1)$ nonzero differences,
whereas under (R) the $\mu(\mu-1)$ numbers $c_i-c_j$ are pairwise distinct.
Vertex values lie in $k_0$ and critical values of $p_e\in k_0[s]$ have degree at
most $d_e-1<\max(a,b)$ over $k_0$, so neither can equal $c$.
\end{proof}

\begin{example}[A rank-six instance]\label{ex:intro}
For
\[
 q=x^4+y^3+xy-y,\qquad D=\operatorname{conv}\{(0,-1),(1,-1),(\tfrac12,0)\},
\]
the six functions $\int_D x^iy^je^{zq}\dd x\dd y$ $(0\le i\le2,\ 0\le j\le1)$ are
algebraically independent over the field of the three edges, and so are their
values at every nonzero algebraic $\xi$ over the edge-value field. See
\S\ref{sec:example}.
\end{example}

\paragraph{Differential-module convention.}
For a system $Y'=EY$ we use its coefficient module: a column of basis
elements $e$ satisfies $\partial e=Ee$. Solutions are differential
homomorphisms out of this module, so the solution functor is contravariant.
Its horizontal representation is dual to the solution representation.
The natural trace duality identifies the corresponding endomorphism and
trace-free endomorphism representations. All module embeddings below are
under the covariant horizontal-fibre equivalence with these identifications.

\section{Polynomial representatives and literal boundary forcing}\label{sec:boundary-construction}
Put $k=\overline{\Q}$ and $F_0=k(z)$.  Let $D$ be a polynomial
two-chain over $k_\R$ as in Definition~\ref{def:polynomial-chain}, and
let $q\in k[x,y]$. For a polynomial two-form
$\omega$, write
\[
 I_D(\omega)=\int_D e^{zq}\omega.
\]
When coefficients of $\omega$ lie in $F_0$, interpret this as a meromorphic
function of $z$ by linearity. For each oriented face parametrization
$\phi_e:[a_e,b_e]\to\A^2$, put $p_e=q\circ\phi_e$.
The actual boundary field $K_{\partial,0}$ is the differential field over
$F_0$ generated by all functions
\[
 \int_{a_e}^{b_e} h(t)e^{zp_e(t)}\dd t,\qquad h\in k[t],
\]
and the exponential functions at their algebraic endpoints. Only the fixed
faces are used; this does not mean the field of all compact line periods.

Let $d$ differentiate only in $x,y$, and set
\[
 d_z=d+z\,dq\wedge,\qquad
 \Hq=\Omega^2_{F_0[x,y]/F_0}/d_z\Omega^1_{F_0[x,y]/F_0}.
\]

\begin{theorem}[Polynomial-representative boundary system]
\label{thm:boundary-system}
The space $\Hq$ is finite dimensional. There are forms
$\omega_i=r_i(x,y)\,dx\wedge dy$, with $r_i\in k[x,y]$, whose classes form
an $F_0$-basis, a matrix $A\in M_n(F_0)$, and polynomial-in-$x,y$ one-forms
$\beta_i\in\Omega^1_{F_0[x,y]/F_0}$ such that
\begin{equation}\label{eq:reduction-system}
 q\omega_i=\sum_jA_{ij}(z)\omega_j+d_z\beta_i.
\end{equation}
The actual integral column $U_i=I_D(\omega_i)$ satisfies
\begin{equation}\label{eq:actual-system}
 U'=AU+b,\qquad b_i=\int_{\partial D}e^{zq}\beta_i\in K_{\partial,0}.
\end{equation}
Every polynomial two-form $\omega$ has an identity
\begin{equation}\label{eq:amplitude-normal}
 \omega=\sum_i a_i(z)\omega_i+d_z\beta,
\end{equation}
where $a_i\in F_0$ and $\beta$ is polynomial in $x,y$. Consequently
\begin{equation}\label{eq:actual-normal}
 I_D(\omega)=\sum_i a_i(z)U_i+
              \int_{\partial D}e^{zq}\beta.
\end{equation}
For any finite set of amplitudes, these functions belong to a finite closed
rational first-order system whose coordinates are actual $E$-functions.
No spatial denominator is introduced. Parameter denominators may occur.
\end{theorem}

\begin{proof}
The polynomial Gauss--Manin complex for $q:\A^2\to\A^1_t$ is
\[
 \bigl(\Omega^{\bullet+2}_{k[x,y]/k}[\partial_t],
             d-dq\wedge\partial_t\bigr),
\]
and its cohomology is holonomic \cite[Proposition~9.1]{Sabbah}.
The Fourier substitution $\partial_t\mapsto-z$, $t\mapsto\partial_z$
turns its differential into $d+z\,dq\wedge$. Fourier transform is exact
on Weyl modules, and localization to $k(z)$ is exact. The degree-zero
cohomology of the localized transformed complex is therefore precisely
$\Hq$, which is finite dimensional over $k(z)$ by holonomicity.
This uses neither cohomological tameness nor the rank and lattice
conclusions stated later in \cite{Sabbah}. In particular, no identification
with a Milnor number is asserted here.

The monomial two-forms with coefficients in $k$ span the quotient over
$F_0$, so a finite subset is a basis. The connection on the quotient is
\[
 \nabla_z[\omega]=[\partial_z\omega+q\omega],
\]
because
\[
 [\partial_z+q,d+z\,dq\wedge]
 =dq\wedge-dq\wedge=0.
\]
Expressing $q\omega_i$ in the basis proves \eqref{eq:reduction-system};
expressing an arbitrary class proves \eqref{eq:amplitude-normal}.

For a one-form polynomial in the spatial variables, there is the literal
identity
\[
 e^{zq}d_z\beta=d_{x,y}(e^{zq}\beta).
\]
Stokes on the original parametrized compact chain proves
\eqref{eq:actual-system} and \eqref{eq:actual-normal}. Each pullback of
$\beta$ to a face is a finite $F_0$-linear combination of polynomial
one-forms in its parameter. Thus every forcing term is an actual face
integral with coefficients in $F_0$.

To see finiteness on the boundary, if $\deg p=d\ge2$, division by
$\partial_t+zp'(t)$ reduces every polynomial amplitude to degree at most
$d-2$. The leading degree of $(\partial_t+zp')h$, for $h\ne0$, is
$\deg h+d-1$, with nonzero leading coefficient in $F_0$. The remainder is
therefore unique. Integration of the exact part gives only endpoint
exponentials. Multiplication by $p$ and the same division give a rational
first-order system for the reduced moments and the endpoint exponentials.
For $d=1$ the twisted operator is surjective on polynomials; for $d=0$ ordinary polynomial antiderivatives suffice. In both cases only endpoint terms remain.
For finitely many faces, this supplies a finite boundary vector; its
fraction field is $K_{\partial,0}$.

The integral coordinates are entire and have algebraic Taylor coefficients.
After pullback to the square they have the form
$\int_{[0,1]^2}P(u,v)e^{zQ(u,v)}\dd u\dd v$. For the first $m$ Taylor
coefficients, one denominator of the form
\[
 d^{m+1}\operatorname{lcm}(1,\ldots,Cm+C_0)^2
\]
suffices, with fixed integers $d,C,C_0$; all conjugates grow exponentially.
The same argument in one variable handles the faces. Together with the
constructed differential systems, these are the $E$-function conditions.
\end{proof}

\begin{proposition}[Actual affine comparison under a change of representatives]
\label{prop:gauge}
Suppose
$\widetilde\omega=T(z)\omega+d_z\gamma$, with $T\in\GL_n(F_0)$.
Put $g=\int_{\partial D}e^{zq}\gamma$. Then the actual columns satisfy
\[
 \widetilde U=TU+g,
\]
and their systems are related by
\[
 \widetilde A=(T'+TA)T^{-1},\qquad
 \widetilde b=Tb+g'-\widetilde A g.
\]
In particular, this is a comparison of the actual affine solution objects,
not a statement only about their homogeneous composition factors.
\end{proposition}
\begin{proof}
The first equality is Stokes, and differentiating it proves the other two.
If two primitives give the same form identity, their difference is
$d_z$-closed and its integral over $\partial D$ is zero by the same Stokes
identity. Thus primitive choices do not introduce an arbitrary constant.
\end{proof}

After adjoining complex constants, write $F=\C(z)$,
$K_\partial=\C K_{\partial,0}$, and work in a field $\M$ of meromorphic
germs containing the actual functions. Integration modulo the actual
boundary field gives a canonical differential map
\begin{equation}\label{eq:canonical-comparison}
 K_\partial\otimes_{F_0}\Hq\longrightarrow\M/K_\partial,
 \qquad [\omega]\longmapsto I_D(\omega)\bmod K_\partial.
\end{equation}
Here $\M/K_\partial$ is used as a differential vector space, not as a
quotient field or ring. This map need not be injective for arbitrary chains.
The stronger criterion, Theorem~\ref{thm:criterion}, proves injectivity rather than building it into a
completion definition.

\section{Linear comparison modulo the boundary span}\label{sec:linear}

\begin{proposition}[Actual linear criterion]\label{prop:linear-criterion}
Suppose an actual column $U$ satisfies $U'=AU+b$ over $F$, where each
$b_i$ lies in a finite-dimensional differential subspace $\Ncal\subset\M$.
If the coefficient module of $A$ is irreducible and $U\notin\Ncal^n$, the
map $e_i\mapsto U_i\bmod\Ncal$ is injective. Thus the coordinates of $U$
are $F$-linearly independent modulo $\Ncal$.
If, moreover, the combined boundary-and-interior column is a vector of
$E$-functions in a closed system over $k[z,z^{-1}]$, its values at every
$\xi\in k^\times$ are $k$-linearly independent modulo the boundary-value span.
\end{proposition}
\begin{proof}
The displayed assignment is a differential map because the forcing lies in
$\Ncal$. Its kernel is a differential submodule. Irreducibility and the
nonzero-image hypothesis force the kernel to vanish. There is no scalar
extension from $F$ to the fraction field $F(\Ncal)$ in this argument.

For the value statement, apply Beukers' linear lifting theorem
\cite[Theorem~3.2, p.~375]{Beukers} to the entire combined vector, including
any redundant boundary coordinates. At the ordinary point $\xi\ne0$ every
algebraic linear relation is the specialization of a rational functional
relation regular at $\xi$. Equivalently, Lemma~3.1 of that paper supplies
polynomial relation rows with full rank on specialization. A functional
relation has every interior coefficient identically zero by the first
part, hence also zero at $\xi$. This proves the assertion for the prescribed
relation, without clearing a denominator that vanishes at $\xi$.
\end{proof}

\begin{lemma}[Strict interior extremum]\label{lem:extremum}
Suppose $q$ is real, $D$ satisfies (E), and the twisted module is irreducible
of rank at least two. Integration modulo $\Ncal$ is injective. In particular
$I_D(dx\wedge dy)\notin\Ncal$ whenever $[dx\wedge dy]\ne0$.
\end{lemma}
\begin{proof}
Consider the minimum case, and put
$c=\min_Dq<d=\min_{|\partial D|}q$.
First omit the artificially adjoined constant $1$ and let $\Ncal_b$ be the
span of the genuine face moments and endpoint exponentials. It is a
differential subspace: differentiation and one-variable Stokes reduction
introduce only these same coordinates. For every $g\in\Ncal_b$ there are
$C,N$ such that, for all sufficiently large real $s$,
\[
 |g(-s)|\le Cs^N e^{-ds}.
\]
Rational coefficients have at most polynomial growth on that ray away from
their finitely many poles. On the other hand, a positive-area sublevel
neighborhood gives, for $0<\varepsilon<d-c$,
\[
 I_D(dx\wedge dy)(-s)\ge A_\varepsilon e^{-(c+\varepsilon)s},
 \qquad A_\varepsilon>0.
\]
Thus the integration map modulo $\Ncal_b$ is nonzero and hence injective.
Its image is an irreducible module of rank at least two. Its intersection
with $(\Ncal_b+F)/\Ncal_b$, a differential module of rank at most one, is
zero. Passing to the quotient by this latter module restores $1$ without
losing injectivity. This includes $c=0$, and also covers the case when an
actual boundary coordinate already equals $1$. The maximum case uses the
positive ray, or equivalently replaces $q$ by $-q$ and $z$ by $-z$.
\end{proof}

The hypothesis concerns the specified face support. Without positivity,
several chain contributions near an extremum can cancel, so the preceding
argument is not an extremum test for arbitrary signed chains.

\section{An actual-solution comparison criterion}\label{sec:criterion}
Let $\mathcal B$ be a finite rational boundary differential system, let
$L_\partial/F$ be a Picard--Vessiot field for that system containing its
actual solution coordinates, and let $\Ncal\subset L_\partial$ be their
finite-dimensional $F$-linear differential span. Include $1$ when needed and put $K_\partial=F(\Ncal)\subset L_\partial$. All fields are embedded in a common no-new-constants differential overfield.
Let $\Tcal_\partial$ be the tensor category generated by $\mathcal B$,
allowing subquotients and duals. Its objects are precisely the differential
modules trivialized by $L_\partial$ \cite[Theorem 1.5.2]{Singer}.

\begin{lemma}[Differentially finite elements of a Picard--Vessiot field]
\label{lem:dfinite}
Every finite-dimensional $F$-differential subspace of $L_\partial$ belongs
to $\Tcal_\partial$.
\end{lemma}
\begin{proof}
Let $R$ be the Picard--Vessiot ring. If $f\in L_\partial$ satisfies a scalar
linear equation over $F$, all its Galois translates satisfy that equation.
Their constant span is finite dimensional. After trivializing the torsor,
a rational function with finite-dimensional translation orbit has no pole:
the union of the polar loci of a finite basis is a proper closed subset
invariant under all translations, whereas the group acts transitively on
itself. This remains valid component by component if the group is
 disconnected. Thus $f\in R$; see the locally finite argument in
\cite[proof of Proposition 1.3.33]{Singer}.

Write $R=F[Y_{ij},(\det Y)^{-1}]$ for a boundary fundamental matrix.
A bounded span of monomials in $Y_{ij}$ and $(\det Y)^{-1}$ is stable
under differentiation, since $Y'=A_\partial Y$ and
$((\det Y)^{-1})'=-\operatorname{tr}(A_\partial)(\det Y)^{-1}$.
Such a span is a quotient of finite sums of tensor constructions in the
boundary module and its determinant dual. Every finite-dimensional
$F$-differential subspace of $R$ lies in one of these spans. Closure under
subquotients and the Picard--Vessiot tensor equivalence
\cite[Theorem 1.5.2]{Singer} prove the claim.
\end{proof}

\begin{lemma}[Regular affine cocycles]\label{lem:affine-cocycle}
Let $G$ be an algebraic group over an algebraically closed field $C_0$
of characteristic zero, with reductive identity component, and let $V$
be a finite-dimensional rational representation. Every regular cocycle
$c(gh)=c(g)+g c(h)$ has the form $c(g)=v-gv$ for some $v\in V$.
\end{lemma}
\begin{proof}
Let $g$ act on $V\oplus C_0$ by
$g(w,t)=(gw+t c(g),t)$. Complete reducibility supplies an invariant
lift $(v,1)$ of $1$ in the trivial quotient, giving the assertion.
Complete reducibility here includes disconnected groups: average a
$G^\circ$-equivariant splitting over the finite component group
\cite[Corollary~22.43]{MilneAG}. Equivalently, this is the vanishing of
algebraic $H^1(G,V)$ in \cite[Proposition~15.15]{MilneAG}.
\end{proof}

\begin{theorem}[Actual one-column comparison]
\label{thm:criterion}
Suppose an actual column $U$ satisfies $U'=AU+b$, with $b_i\in\Ncal$,
and $n\ge2$. Assume:
\begin{enumerate}
\item the homogeneous Galois group over $F$ contains $\SL_n$;
\item its adjoint module $\End^0(A)$ does not belong to $\Tcal_\partial$;
\item at least one coordinate of $U$ is not in $\Ncal$.
\end{enumerate}
Then $U_1,\ldots,U_n$ are algebraically independent over
$K_\partial\subset L_\partial$. In the setting of
\cref{thm:boundary-system}, \eqref{eq:canonical-comparison} is injective,
and its image is the span of the actual polynomial-amplitude periods
modulo $K_\partial$.
\end{theorem}

\begin{proof}
Let $E=\Ncal+\sum_i FU_i$. The differential module $E/\Ncal$ is a
quotient of the coefficient module associated with $A$. Use the coefficient module with basis $e_i$ and
$\partial e_i=\sum_j A_{ij}e_j$; the map $e_i\mapsto U_i\bmod\Ncal$
is a differential map. Its horizontal representation is dual to the
solution representation of $Y'=AY$, so it is irreducible and has the same
adjoint tensor module. By the third assumption, the quotient is nonzero and hence is
that entire irreducible module.

If all $U_i$ belonged to $L_\partial$, \cref{lem:dfinite} would put $E$,
then $E/\Ncal$, and then its adjoint module in $\Tcal_\partial$,
contradicting the second assumption. Thus $U\notin L_\partial^n$.

In a joint Picard--Vessiot extension for $A$ and the boundary system, the
kernel of restriction to $L_\partial$ maps to a normal subgroup $H$ of
the homogeneous group $G\subset\GL_n$. A normal subgroup of a group
containing $\SL_n$ either contains $\SL_n$ or has trivial projective
image. Indeed, if $H\cap\SL_n$ is not all of $\SL_n$, it is finite central.
For each $h\in H$, the commutator map from the connected group $\SL_n$
to this finite intersection is constant and equals the identity at $1$.
Thus $h$ centralizes $\SL_n$ and is scalar. This also excludes a hidden
noncentral finite projective image. In the latter, projectively trivial case, $H$ acts
trivially on $\End^0(A)$, so the adjoint module is trivialized by
$L_\partial$, a contradiction. Therefore the homogeneous group after
base change to $L_\partial$, and hence to $K_\partial$, contains $\SL_n$.

Let $Y$ be a fundamental matrix over a joint field for the inhomogeneous
system over $K_\partial$. Its affine Galois group is a subgroup of
$\C^n\rtimes G_{K_\partial}$, acting by
$\sigma(U)=U+Yc_\sigma$. Its translation kernel is an invariant vector
subspace, hence either $0$ or $\C^n$.
If it is $\C^n$, translations make the orbit of $U$ Zariski dense in
$\A^n$. If it is zero, the remaining regular algebraic cocycle of the
homogeneous group is a coboundary by \cref{lem:affine-cocycle}.
Here reductivity of its identity component follows
also directly: a unipotent radical would lie in $\SL_n$ and be normal
under $\SL_n$, which has no nontrivial connected normal unipotent
subgroup. Explicitly, writing $\sigma(Y)=Yg_\sigma$, the cocycle
can be written $c_\sigma=g_\sigma c-c$; hence $U-Yc$ is fixed. Thus
\[
 U=a+Yc,\qquad a\in K_\partial^n,\quad c\in\C^n.
\]
The vector $c$ is nonzero, since otherwise $U\in K_\partial^n$. The
$\SL_n$-orbit of a nonzero vector is $\A^n\setminus\{0\}$, again dense.
In either case a polynomial over $K_\partial$ vanishing at $U$ vanishes
on a dense affine orbit and is zero. Linear independence modulo the
boundary field, and then the last assertion by normal-form reduction,
follow immediately.
\end{proof}

\begin{remark}
The third condition concerns only rational \emph{linear} combinations of a
finite actual boundary vector. It is strictly weaker than the desired
nonmembership in the boundary fraction field. The proof is what upgrades
this linear test to the fraction-field statement. A nonzero abstract
cohomology class alone would not suffice.
\end{remark}

\section{Normal form for the class \texorpdfstring{$(W)$}{(W)}}

\begin{lemma}\label{lem:normal}
Let $q$ be of class $(W)$ (coprimality is not used here).
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item Every $r\in k[x,y]$ can be written
 $r=\sum_{m\in B}a_m(z)m+L_xP+L_yQ$ with $a_m\in k[z^{-1}]$ and
 $P,Q\in z^{-1}k[z^{-1}][x,y]$.
\item If $\sum_{m\in B}a_m m=L_xP+L_yQ$ with $a_m\in F_0$ and
 $P,Q\in F_0[x,y]$, then all $a_m=0$.
\item Consequently $B$ is an $F_0$-basis of $\Hq$ and a $k[z,z^{-1}]$-basis of
 $G=\Omega^2[z,z^{-1}]/d_z\Omega^1[z,z^{-1}]$. In this basis
 $\nabla_z[m]=[qm]=\sum_{m'}A_{mm'}[m']$ with
 \[
  A=A_0+A_1z^{-1}+\dots+A_sz^{-s}\in M_\mu(k[z^{-1}]),
 \]
 and $A_0$ is the matrix of multiplication by $q$ on
 $k[x,y]/(q_x,q_y)$ in the basis $B$. Under \textup{(M)} its eigenvalues are
 $c_1,\dots,c_\mu$, each simple.
\end{enumerate}
The same statements hold with $k$ replaced by $\C$, and the reduction and independence arguments also apply after specialization at every $z=\xi\ne0$.
\end{lemma}
\begin{proof}
(a) Let $x^my^n$ be a monomial of $r$, with coefficient $\gamma$, of maximal
weight among those not in $B$. If $m\ge a-1$ put $v=\gamma x^{m-a+1}y^n/(a\alpha z)$.
Then $L_xv=\gamma x^my^n+(\gamma/a\alpha)\,q_{<,x}x^{m-a+1}y^n+v_x$, and the last
two terms have weight strictly below $\wt(x^my^n)$ because
$\wt(q_{<,x})<ab-b$. Replace $r$ by $r-L_xv$. If $m<a-1$ then $n\ge b-1$ and one
uses $L_y$ symmetrically. The maximal weight of a monomial outside $B$, with its
multiplicity among the finitely many monomials of that weight, strictly
decreases, so the process stops.

(b) Among all pairs $(P,Q)$ representing the given combination choose one
minimizing $\varpi=\max(\wt P+ab-b,\ \wt Q+ab-a)$. Let $P^{\rm top}$ and $Q^{\rm top}$ be the components of $P$ and $Q$ of weights
$\varpi-ab+b$ and $\varpi-ab+a$ (one of them may be zero). The weight-$\varpi$
component of $L_xP+L_yQ$ is $z(a\alpha x^{a-1}P^{\rm top}+b\beta y^{b-1}Q^{\rm top})$. If it
is nonzero it is a nonzero element of the monomial ideal $(x^{a-1},y^{b-1})$,
which cannot equal the weight-$\varpi$ component of a combination of monomials
of $B$. Hence it vanishes, and since $x^{a-1},y^{b-1}$ is a regular sequence,
$P^{\rm top}=b\beta y^{b-1}R$, $Q^{\rm top}=-a\alpha x^{a-1}R$. As $L_x$ and $L_y$
commute, $(P-L_y(R/z),\,Q+L_x(R/z))$ represents the same element and has smaller
$\varpi$ unless $P=Q=0$. So $P=Q=0$ and all $a_m=0$.

(c) The first two assertions follow from (a) and (b). In (a), the terms of
order $z^0$ give $r\equiv\sum a_m(\infty)m$ modulo $(q_x,q_y)$, and the argument
of (b) with $z$ removed shows $B$ is a basis of the Jacobian algebra; this
identifies $A_0$. That algebra is the product of its local algebras at the
critical points, on each of which $q$ has the single eigenvalue $q(P)$, with
multiplicity the local Milnor number.
\end{proof}

\section{Period calculus and irreducibility of \texorpdfstring{$\Hq$}{Hq}}

Let $S=\C\setminus\{c_1,\dots,c_\mu\}$, $C_t=q^{-1}(t)$. The arguments below
use three geometric facts.
\begin{enumerate}[label=\textup{(G\arabic*)},leftmargin=2.8em]
\item $q$ is a locally trivial fibration over $S$; every fibre of $q$ is
 reduced and irreducible; for $t\in S$, $H_1(C_t;\C)$ has dimension $\mu$ and
 its intersection form is nondegenerate.
\item The local monodromy $T_i$ around $c_i$ is the Picard--Lefschetz
 transvection $\delta\mapsto\delta\pm\langle\delta,\nu_i\rangle\nu_i$, and the vanishing
 period $\int_{\nu_i(t)}dx\wedge dy/dq$ is holomorphic at $c_i$ with a nonzero
 value there; in particular $\nu_i\ne0$ and $T_i\ne1$.
\item $\pi_1(S)$ acts irreducibly on $H_1(C_t;\C)$.
\end{enumerate}

\begin{proposition}[Geometry of the class $(W)$]\label{prop:geometry}
For $q$ of class $(W)$ satisfying \textup{(M)}, \textup{(G1)--(G3)} hold.
\end{proposition}
\begin{proof}
\emph{Fibres.} The top weighted form of $q-t$ is $\alpha x^a+\beta y^b$, which is
irreducible in $\C[x,y]$ because $\gcd(a,b)=1$. The top form of a product is
the product of the top forms, so $q-t$ is irreducible; in particular every
fibre is reduced and irreducible.

\emph{Tameness.} Put $R=\max(|x|^{1/b},|y|^{1/a})$, $X=x/R^b$, $Y=y/R^a$. Then
$R^{-(ab-b)}q_x=a\alpha X^{a-1}+o(1)$ and $R^{-(ab-a)}q_y=b\beta Y^{b-1}+o(1)$
uniformly on $\max(|X|,|Y|)=1$ as $R\to\infty$, and one of the two leading terms
has modulus bounded below there. Hence $\|\nabla q\|\to\infty$ at infinity, so
$q$ is tame in the sense of Broughton \cite[Definition~3.1]{Br}: $\|\partial q\|$
is bounded away from $0$ outside a compact neighbourhood of the critical
points. For tame polynomials, \cite[p.~230]{Br} shows that $q$ is locally
trivial over any region of the target containing no critical value, and
\cite[Theorem~1.2 and p.~231]{Br} gives $H_1(C_t;\Z)\cong\Z^{\mu'}$ for a regular
value $t$, where $\mu'$ is the sum of the Milnor numbers at the critical points;
by Lemma~\ref{lem:normal}(c), $\mu'=\dim\C[x,y]/(q_x,q_y)=\mu$.

\emph{Local model and stability.} Write
\[
 f_\epsilon(X,Y)=\alpha X^a+\beta Y^b+
 \sum_{bi+aj<ab}q_{ij}\epsilon^{ab-bi-aj}X^iY^j.
\]
Every exponent of $\epsilon$ is a positive integer, so this is a holomorphic
deformation of $f_0=\alpha X^a+\beta Y^b$. For $\epsilon\ne0$ it equals
$\epsilon^{ab}q(\epsilon^{-b}X,\epsilon^{-a}Y)$; its critical points and values
are $(\epsilon^b x_i,\epsilon^a y_i)$ and $\epsilon^{ab}c_i$.
Choose a Milnor ball $\overline B_r$ for $f_0$, and choose $\eta>0$ so that its
levels $|t|\le2\eta$ are transverse to $\partial B_r$. Compactness and
$C^1$ convergence preserve this transversality for $f_\epsilon$ with
$|t|\le\eta$ when $|\epsilon|$ is sufficiently small. Shrink the parameter disk
so that all critical points lie in $B_{r/2}$ and all critical values have
modulus less than $\eta/2$.

At the fixed value $t_* =\eta$, the family
\[
 \{(\epsilon,X,Y):f_\epsilon(X,Y)=t_*,\ (X,Y)\in\overline B_r\}
 \longrightarrow\{\epsilon:|\epsilon|<\epsilon_0\}
\]
is a proper submersion, including on its boundary. The boundary form of
Ehresmann's theorem therefore identifies its fibres with the Milnor fibre of
$f_0$. This is also the perturbation comparison in \cite[\S2.1,
pp.~29--31]{AGV}. For a fixed small nonzero $\epsilon$, the local proper
submersion over the disk minus the critical values transports this
identification to every regular level there. Put
$S_t=f_\epsilon^{-1}(t)\cap\overline B_r$ and $C_t=f_\epsilon^{-1}(t)$.
By \cite[Theorem~2.1, p.~31]{AGV} a distinguished set of vanishing cycles
$\Delta_1,\ldots,\Delta_\mu$ is a basis of $H_1(S_t;\Z)$.
For a plane-curve singularity the kernel of the intersection form has
dimension $r_0-1$, where $r_0$ is the number of branches
\cite[\S3.6, p.~100]{AGV}. The binomial germ $f_0$ is irreducible, so this
form is nondegenerate; compare also \cite[p.~411, Example~2]{AGV}.

\emph{Compatible local and global transport.} Tameness is preserved by the
fixed nonzero rescaling. Over a relatively compact target neighborhood $U$
whose closure avoids the critical values, $\|\nabla f_\epsilon\|$ is bounded
below: use tameness outside a compact set and compactness inside it.
A bounded horizontal lift of a constant target tangent vector $v\in\C$ is
\[
 V_v=v\,\frac{\overline{\nabla f_\epsilon}}{\|\nabla f_\epsilon\|^2},
 \qquad df_\epsilon(V_v)=v.
\]
Boundary transversality supplies a smooth horizontal lift tangent to
$\partial B_r$. On a compact collar patch it to $V_v$ by a partition of unity.
The patched lift remains horizontal and bounded and is tangent to the sphere.
Its flows exist for the required finite times, preserve the sphere and its two
sides, and yield compatible local trivializations of the pair $(C_t,S_t)$.
This uses both tameness and transversality, following the bounded-lift
construction in \cite[pp.~229--230]{Br}.

Inclusion $j:S_t\hookrightarrow C_t$ preserves intersection numbers. Hence
$j_*v=0$ implies $\langle v,u\rangle=\langle j_*v,j_*u\rangle=0$ for every $u$,
and local nondegeneracy gives $v=0$. The global and local homology groups both
have dimension $\mu$, so $j_*$ is an isomorphism. The compatible transport
above makes it an isomorphism of local systems. The punctured disk contains
all critical values and its inclusion in their complement in $\C$ induces an
isomorphism on fundamental groups. Thus the global intersection form is
nondegenerate and its monodromy is that of this morsification. Rescaling back
to $q$ proves the remaining assertions of (G1).

\emph{(G2).} The Picard--Lefschetz formula is \cite[\S1.3, p.~26]{AGV}. At a
nondegenerate critical point choose holomorphic coordinates with
$q=c_i+uv$, $dx\wedge dy=J\,du\wedge dv$. The vanishing cycle is
$\{uv=t-c_i,\ |u|=r\}$ and $dx\wedge dy/dq=-J\,du/u$ on $C_t$, so the vanishing
period is $\mp2\pi i\sum_\kappa J_{\kappa\kappa}(t-c_i)^\kappa$, holomorphic with
value $\mp2\pi iJ(0)\ne0$ at $c_i$. Hence $\nu_i\ne0$, and $T_i\ne1$ by
nondegeneracy of the form.

\emph{(G3).} By the previous steps $H_1(C_t)$ has the basis
$\Delta_1,\dots,\Delta_\mu$, the global monodromy group is generated by the
Picard--Lefschetz transformations $T_{\Delta_i}$, and the form is nondegenerate.
By the theorem of Gabrielov and Lazzeri \cite[Theorem~3.3]{AGV}, the diagram of
a singularity relative to any distinguished basis is connected: the graph on
$\{1,\dots,\mu\}$ with an edge when $\langle\Delta_i,\Delta_j\rangle\ne0$ is
connected. (The diagram is defined after stabilization, which changes
off-diagonal intersection numbers only by signs; self-intersections may change.) Let $W\ne0$ be invariant. By
nondegeneracy there are $w\in W$ and $i$ with $\langle w,\Delta_i\rangle\ne0$;
then $(T_{\Delta_i}-1)w=\pm\langle w,\Delta_i\rangle\Delta_i$ puts $\Delta_i$ in
$W$, and $(T_{\Delta_j}-1)\Delta_i=\pm\langle\Delta_i,\Delta_j\rangle\Delta_j$
propagates membership along the connected graph. So $W=H_1$.
\end{proof}

For a horizontal family of cycles $\delta(t)\subset C_t$ over a simply connected
$U\subset S$ and $\omega=\sum_m z^m\omega_m\in\Omega^2_{\C[x,y]}[z]$ put
\[
 \pi_{\omega_m}(t)=\int_{\delta(t)}\frac{\omega_m}{dq},\qquad
 \Pi_\delta(\omega)(t)=\sum_m(-\partial_t)^m\pi_{\omega_m}(t).
\]
\begin{lemma}[Weyl intertwining]\label{lem:Pi}
$\Pi_\delta(z\omega)=-\partial_t\Pi_\delta(\omega)$,
$\Pi_\delta(\partial_z\omega+q\omega)=t\,\Pi_\delta(\omega)$, and
$\Pi_\delta(d_z\beta)=0$ for $\beta\in\Omega^1[z]$.
\end{lemma}
\begin{proof}
The first is the definition. Since $q=t$ on $C_t$, $\pi_{q\omega_m}=t\pi_{\omega_m}$,
and $(-\partial_t)^mt=t(-\partial_t)^m-m(-\partial_t)^{m-1}$ gives the second.
For a polynomial one-form $\beta_0$, $\pi_{dq\wedge\beta_0}=\int_{\delta(t)}\beta_0$
and $\pi_{d\beta_0}=\partial_t\int_{\delta(t)}\beta_0$ (Gelfand--Leray); the two
contributions to $\Pi_\delta((d+z\,dq\wedge)\beta)$ cancel termwise.
\end{proof}

\begin{lemma}[Period injectivity]\label{lem:injective}
Assume \textup{(G1)}, \textup{(G3)} and $\mu\ge2$. If $\Pi_\delta(\omega)\equiv0$
for every $\delta$, then $[\omega]=0$ in $\Hq\otimes\C$.
\end{lemma}
\begin{proof}
If $d\theta=\omega'$ then $d_z\theta=\omega'+z\,dq\wedge\theta$, so
$[\omega']=-z[dq\wedge\theta]$. Write $\omega=\sum_{m=0}^Nz^m\omega_m$ and apply this to the lowest coefficient:
subtracting $d_z\theta_0$ removes the $z^0$ term and changes only the
coefficient of $z^1$. After $N$ steps $\omega\equiv z^N\omega^\sharp$ modulo
$d_z\Omega^1[z]$ with $\omega^\sharp$ independent of $z$, and
$\Pi_\delta(\omega)=(-\partial_t)^N\pi_{\omega^\sharp}$ by Lemma~\ref{lem:Pi}. Thus
every branch of every period of $\alpha^\sharp=\omega^\sharp/dq$ is a polynomial of
degree $<N$ (zero when $N=0$), hence single valued: $\int_{(g-1)\delta}\alpha^\sharp=0$ for all
$g\in\pi_1(S)$. The span of the $(g-1)\delta$ is an invariant subspace, nonzero
because an irreducible representation of dimension $\ge2$ is nontrivial; by
(G3) it is all of $H_1$. So all periods of $\alpha^\sharp$ vanish. Choose
$\theta^\sharp$ with $d\theta^\sharp=\omega^\sharp$. Its periods have derivative
zero, hence are constant, hence single valued, hence (same argument) zero. So
$\theta^\sharp$ is exact along the generic fibres. The critical locus is finite
and all fibres are connected and nonempty; these give Bonnet's primitive
and quasi-fibered hypotheses for a map to the line. Thus
\cite[Definitions~1.3--1.4 and Theorem~1.5]{Bonnet} gives
$\theta^\sharp=dR+a\,dq$. Then
$\omega^\sharp=da\wedge dq=d_z(a\,dq)$ and $[\omega]=\pm z^N[\omega^\sharp]=0$.
\end{proof}

\begin{proposition}[Irreducibility]\label{prop:irred}
Assume \textup{(G1)--(G3)} and $\mu\ge2$. Every nonzero element of
$\Hq\otimes_{F_0}F$ has minimal differential operator of order $\ge\mu$ over
$F$. With Lemma~\ref{lem:normal}, $\Hq\otimes F$ is an irreducible differential
module of rank $\mu$.
\end{proposition}
\begin{proof}
Let $\eta\ne0$. Multiplying $\eta$ by an element of $F^\times$ changes neither
the differential submodule it generates nor the minimal order of an
annihilator (Leibniz), so we may assume $\eta=[\omega]$ with
$\omega\in\Omega^2_\C[z]$. Let
$P=\sum_{l=0}^rp_l(z)\nabla_z^l$, $p_l\in\C[z]$ not all zero, satisfy
$P\eta=0$. Multiplying $P$ on the left by a polynomial in $z$, which does not change $r$,
we may assume $P(z,\nabla_z)\omega=d_z\beta$ with $\beta\in\Omega^1[z]$. By
Lemma~\ref{lem:Pi}, for every $\delta$,
\[
 \widehat P\,\Pi_\delta(\omega)=0,\qquad
 \widehat P=\sum_lp_l(-\partial_t)\,t^l=\sum_{n=0}^Na_n(t)\partial_t^n,
 \qquad a_N(t)=(-1)^N\sum_l p_{l,N}\,t^l,
\]
where $N=\max\deg p_l$ and $p_{l,N}$ is the coefficient of $z^N$ in $p_l$. So
$a_N\ne0$ and $\deg a_N\le r$.
The map $\delta\mapsto\Pi_\delta(\omega)$ from $H_1(C_{t_0};\C)$ to germs at $t_0$
is linear, compatible with analytic continuation, and nonzero by
Lemma~\ref{lem:injective}; by (G3) it is injective. If $a_N(c_i)\ne0$, every
solution germ of $\widehat P$ near $c_i$ is holomorphic at $c_i$, so
continuation around $c_i$ is trivial on the image, contradicting $T_i\ne1$.
Hence $a_N$ vanishes at $c_1,\dots,c_\mu$ and $r\ge\deg a_N\ge\mu$. A proper
nonzero submodule would contain an element with minimal operator of order
$<\mu$.
\end{proof}

\section{The exponential torus and \texorpdfstring{$\SL_\mu$}{SL}}

Consider $Y'=AY$ with $A$ as in Lemma~\ref{lem:normal} and let $G\subset\GL_\mu$
be its differential Galois group over $F$, acting on the solution space $V$.

\begin{lemma}[Formal diagonalization]\label{lem:formal}
Let $A=\sum_{j\ge0}A_jw^j$, $w=1/z$, with $A_0$ having distinct eigenvalues
$c_1,\dots,c_n$. Then $Y'=AY$ has a formal fundamental matrix
$\widehat Y=\widehat H(w)\,z^{\Lambda}e^{Cz}$ with $C=\operatorname{diag}(c_i)$,
$\Lambda$ a constant diagonal matrix and $\widehat H\in\GL_n(\C[[w]])$.
\end{lemma}
\begin{proof}
After a constant change of basis $A_0=C$. Seek $\widehat H=\sum_{k\ge0}H_kw^k$,
$H_0=I$, with $\widehat H'=A\widehat H-\widehat H(C+\Lambda w)$; then
$\widehat Hz^\Lambda e^{Cz}$ is a solution. Since $(w^k)'=-kw^{k+1}$, the
coefficient of $w^k$ gives, for $k\ge1$,
\[
 -(k-1)H_{k-1}=[C,H_k]+\sum_{j=1}^kA_jH_{k-j}-H_{k-1}\Lambda .
\]
For $k=1$ put $\Lambda=\operatorname{diag}(A_1)$; the off-diagonal entries
$(c_i-c_l)(H_1)_{il}$ of $[C,H_1]$ determine the off-diagonal part of $H_1$.
For $k\ge2$ the diagonal part of the equation reads
$-(k-1)\operatorname{diag}H_{k-1}=\operatorname{diag}\bigl(A_1^{\rm off}H_{k-1}^{\rm off}
+\sum_{j=2}^kA_jH_{k-j}\bigr)$, which determines $\operatorname{diag}H_{k-1}$ from
quantities already known, and the off-diagonal part determines
$H_k^{\rm off}$. Induction on $k$ constructs $\widehat H$.
\end{proof}

\begin{proposition}[Separated-root group criterion]\label{prop:SL}
Let $A\in M_\mu(\C[z^{-1}])$, $\mu\ge2$, define an irreducible differential
module. Suppose its leading matrix $A_0$ has simple eigenvalues
$c_1,\ldots,c_\mu$ satisfying (R). Then its differential Galois group over
$F$ contains $\SL_\mu$. In particular this holds for the class (W) under
(M),(R), by Propositions~\ref{prop:geometry} and~\ref{prop:irred}.
\end{proposition}
\begin{proof}
\emph{Formal solution and a diagonal subgroup.} Let $\mathfrak K=\C((w))$ with
$'=d/dz=-w^2d/dw$. By the hypothesis on $A$ and Lemma~\ref{lem:formal},
$\widehat H'=A\widehat H-\widehat H(C+\Lambda w)$ with
$C=\operatorname{diag}(c_i)$, $\Lambda=\operatorname{diag}(\lambda_i)$,
$\widehat H\in\GL_\mu(\C[[w]])$. Let $K_0$ be a Picard--Vessiot extension of
$\mathfrak K$ for the diagonal system $Y'=(C+\Lambda w)Y$; it is generated by
nonzero $u_i$ with $u_i'=(c_i+\lambda_iw)u_i$. Then
$\widehat Y=\widehat H\operatorname{diag}(u_i)$ is a fundamental matrix of
$Y'=AY$ in $K_0$, and since $K_0$ has constants $\C$,
$\widehat L=F(\widehat Y_{ij})$ is a Picard--Vessiot extension of $F$; $G$ is its
group, written in the basis of columns of $\widehat Y$. Every
$\sigma\in\Gamma=\Gal(K_0/\mathfrak K)$ multiplies each $u_i$ by a constant, so
it restricts to an element of $G$ which is diagonal. Let $D_\Gamma\subset G$ be
the resulting closed subgroup of the diagonal torus. A character
$x^n=\prod x_i^{n_i}$ is trivial on $D_\Gamma$ iff $\prod u_i^{n_i}$ is
$\Gamma$-fixed, i.e.\ lies in $\mathfrak K$. An element $f\in\mathfrak K^\times$
has $f'/f\in w\C[[w]]$, while
$(\prod u_i^{n_i})'/\prod u_i^{n_i}=\sum n_ic_i+(\sum n_i\lambda_i)w$; so such
$n$ satisfy $\sum n_ic_i=0$. A closed subgroup of a torus is the common kernel
of the characters trivial on it, hence
\[
 D_\Gamma\supseteq T:=\{d:\ d^n=1\ \text{whenever}\ \textstyle\sum n_ic_i=0\}.
\]
$T$ is a torus with character group $\Z^\mu/\{n:\sum n_ic_i=0\}\cong\sum\Z c_i$,
acting on the $i$th basis vector with weight $c_i$; being connected,
$T\subset G^0$.

\emph{Root decomposition.} By (R) the weights $c_i-c_j$ $(i\ne j)$ of $T$ on
$\mathfrak{gl}_\mu$ are pairwise distinct and nonzero, so
$\mathfrak g=\Lie G^0=(\mathfrak g\cap\mathfrak d)\oplus\bigoplus_{(i,j)\in R}\C E_{ij}$,
$\mathfrak d$ the diagonal matrices. $G$ is reductive because $V$ is a faithful
irreducible representation by hypothesis, so $G^0$ is
reductive; $\mathfrak g\cap\mathfrak d$ is the centralizer of $\Lie T$, a Cartan
subalgebra, and therefore $R=-R$. Also $R$ is closed under
$(i,j),(j,l)\mapsto(i,l)$. So $R$ defines an equivalence relation with classes
$I_1,\dots,I_s$; each $V_{I_a}=\Span\{e_i:i\in I_a\}$ is an irreducible
$G^0$-module and they are pairwise nonisomorphic, so the $G^0$-submodules of
$V$ are exactly the sums of the $V_{I_a}$.

\emph{One class.} Since $G^0$ is normal, $G$ permutes the $V_{I_a}$. The fixed
field $E_0$ of $G^0$ in $\widehat L$ is a finite Galois extension of $F$ with
group $G/G^0$. Under the isomorphism of $\widehat L$ with the Picard--Vessiot
field generated by an analytic fundamental matrix, its elements are algebraic
functions meromorphic on the universal cover of $\C^\times$ (the system is
singular only at $0,\infty$), so $E_0=F(\zeta)$ with $\zeta^d=z$. The image of
$D_\Gamma$ in $\Gal(E_0/F)$ has fixed field $E_0\cap\mathfrak K$. This is
$F(\zeta^{d/d'})$ for some $d'\mid d$, and
$(\zeta^{d/d'})^{d'}=w^{-1}$ forces $d'=1$ because $w$-orders in $\mathfrak K$
are integers. So $D_\Gamma$ maps onto $G/G^0$, i.e.\ $G=G^0D_\Gamma$. Diagonal
matrices preserve each $V_{I_a}$, so each $V_{I_a}$ is $G$-stable and
irreducibility gives $s=1$. Then every $E_{ij}$ lies in $\mathfrak g$ and
$\SL_\mu\subset G^0$.
\end{proof}

\section{A nonempty open phase locus}\label{sec:root-locus}

\begin{proposition}[Zariski-open separated critical values]\label{prop:root-open}
Fix coprime $a,b\ge2$ and nonzero leading coefficients $\alpha,\beta$.
In the affine space of \emph{all} coefficients of $q_<$ of weight less than
$ab$, the conditions (M),(R) define a nonempty Zariski-open subset.
\end{proposition}
\begin{proof}
The leading partial derivatives form the monomial regular sequence
$x^{a-1},y^{b-1}$. The weighted division used in Lemma~\ref{lem:normal}
therefore gives a finite free universal Jacobian algebra of rank $\mu$.
Its reduced-fibre locus, with distinct critical values, is open. It is
nonempty: take univariate Morse polynomials in the two variables and choose
their lower coefficients so that the two finite sets of critical values
have distinct pairwise sums. Scaling the critical points of one univariate
polynomial varies its critical values by a nonzero scalar while keeping its
prescribed leading coefficient; only finitely many scalars are excluded.
Call this irreducible open parameter space $U$.

Over $U$ the critical-point scheme is finite etale. Pass to its finite etale
cover labeling all points $P_i$ and values $c_i$. For an allowed coefficient
variation $h$, differentiation of $c_i=q(P_i)$ gives
$dc_i(h)=h(P_i)$, since $dq(P_i)=0$.

Suppose first $a,b\ge3$. Every polynomial of ordinary degree at most two
has weight less than $ab$. At a forbidden equality
$c_i+c_l-c_j-c_k=0$, its differential cannot vanish on all these variations.
Indeed equality of evaluations for every linear and quadratic $h$ says
that the pairs $(P_i,P_l)$ and $(P_j,P_k)$ have equal sums and second-moment
matrices. Writing a pair as $(s+v)/2,(s-v)/2$, those data determine $vv^T$;
over a field of characteristic zero, $vv^T=ww^T$ forces $w=\pm v$.
Thus the unordered pairs coincide, including multiplicities. Under
$i\ne j$, $k\ne l$, the only possibility is the identical ordered
difference $(i,j)=(k,l)$, which was excluded. Each forbidden equality
therefore defines a proper closed subset on every component of the cover.

If $b=2$, completing the square in
$q=\beta y^2+P(x)y+Q(x)$ gives a degree-$a$ polynomial in $x$.
On $U$ its $a-1$ critical $x$-coordinates are distinct. The allowed
variations $1,x,\ldots,x^{a-2}$ have an invertible Vandermonde evaluation
matrix, so no forbidden equality has identically zero differential.
The case $a=2$ is symmetric. The finite union of the forbidden loci has
proper closed image under the finite label cover. Its complement in $U$
is the required nonempty open subset.
\end{proof}

\begin{example}[Strictly weaker than rational independence]\label{ex:R-not-Q}
Let
\[
 p=x^5-\frac54x^4-\frac{35}{3}x^3+\frac52x^2+30x,
 \qquad q=p(x)+y^2.
\]
Then $p'=5(x+2)(x+1)(x-1)(x-3)$ and its critical values are
\[
 -\frac{26}{3},\quad -\frac{217}{12},\quad
 \frac{247}{12},\quad -\frac{243}{4}.
\]
Their twelve ordered differences are distinct (an exact rational check),
so (M),(R) hold. The values are rational, so the three differences from
one base value are rationally dependent: (Q) fails.
\end{example}

\begin{remark}
The proposition concerns the full weighted coefficient space, not every
sparse subfamily. A separable family with two critical points in each
variable has additive rectangles and can fail (R) identically. Nor are
(S),(S$^*$),(E) Zariski-open conditions on that space: they concern an
actual real chain. Root separation is a sufficient group certificate;
its failure does not imply that the Galois group is smaller.
\end{remark}

\section{Face disjointness}

\paragraph{Stable lattices at infinity.}
Put $R_\infty=\C[[w]]$, $K_\infty=\C((w))$ and
$\delta=d/dz=-w^2d/dw$. A lattice in a differential module over $K_\infty$
is a finite free $R_\infty$-submodule spanning it. A lattice $L$ is stable if
$\partial L\subset L$. Since $\delta(R_\infty)\subset wR_\infty$, its
operator induces a $\C$-linear operator on $L/wL$, called the leading
operator of this stable lattice. In the coefficient-module convention its
matrix for a system $Y'=E(w)Y$ is $E(0)^{\mathsf T}$, which has the same
spectrum as $E(0)$.

\begin{lemma}[Stable lattices and subquotients]\label{lem:lattice}
Let $L\subset M$ be a stable lattice and $N\subset M$ a differential
submodule. Then $L_N=L\cap N$ and $L_{M/N}=\operatorname{im}(L\to M/N)$
are stable lattices, and
\[
 0\longrightarrow L_N/wL_N\longrightarrow L/wL
 \longrightarrow L_{M/N}/wL_{M/N}\longrightarrow0
\]
is exact and compatible with the leading operators. Their characteristic
polynomials therefore multiply. In particular a direct sum of successive
quotients of a differential-module filtration has a stable lattice with the
same leading characteristic polynomial as $L$.
\end{lemma}
\begin{proof}
The intersection is a saturated, finitely generated submodule of $L$:
if $wv\in L\cap N$ and $v\in L$, then $v\in N$ because $N$ is a
$K_\infty$-vector space. The intersection and the quotient are free over the
discrete valuation ring $R_\infty$ and span the desired spaces. Stability
is inherited. Since the quotient is free, reduction modulo $w$ preserves
exactness. Also $\delta(w)=-w^2$, so each leading operator is well-defined
and the sequence intertwines them. Apply this successively to the filtration.
\end{proof}

\begin{lemma}[Detection of a rank-one leading coefficient]\label{lem:rankone}
If a module $M$ with stable lattice $L$ contains a nonzero vector $v$ with
$\partial v=(d+\rho w)v$, $d,\rho\in\C$, then $d$ is an eigenvalue of the
leading operator on $L/wL$.
\end{lemma}
\begin{proof}
The saturated lattice $L\cap K_\infty v$ has a generator $fv$, where
$f=w^m u$ with $u\in R_\infty^\times$. Its coefficient is
\[
 d+\rho w+\frac{\delta f}{f},\qquad
 \frac{\delta f}{f}=-mw-w^2\frac{u_w}{u}\in wR_\infty.
\]
Its leading eigenvalue is therefore $d$. Its reduction injects into $L/wL$
by Lemma~\ref{lem:lattice}.
\end{proof}

\begin{corollary}[A leading-spectrum obstruction]\label{cor:face-lattice}
Suppose $M$ has a stable lattice with leading spectrum $\Sigma$. Let $P$
admit a basis over $K_\infty$ with
$\partial e_i=(c_i+\lambda_iw)e_i$. If
\[
 \End^0(P)\hookrightarrow\End(M^{\rm ss})
\]
is a differential-module embedding, then $c_i-c_j\in\Sigma-\Sigma$ for
all $i\ne j$.
\end{corollary}
\begin{proof}
By Lemma~\ref{lem:lattice}, $M^{\rm ss}$ has a stable lattice $L^{\rm ss}$
with the same leading characteristic polynomial. The lattice
$\End_{R_\infty}(L^{\rm ss})$ is stable; its leading operator is the
commutator with that of $L^{\rm ss}$, with eigenvalues $s-s'$ for
$s,s'\in\Sigma$. The vector $e_i\otimes e_j^*$ is trace-free for $i\ne j$
and has differential coefficient
$c_i-c_j+(\lambda_i-\lambda_j)w$. Its image in the endomorphism module is
nonzero, so Lemma~\ref{lem:rankone} gives the result.

If $M^{\rm ss}$ was taken over $F$ first, extend a composition series from
$F$ to $K_\infty$ and apply the lattice lemma to this filtration. Its
quotients need not remain simple. No assertion that semisimplification
commutes with this extension is used.
\end{proof}

For a face polynomial $p$ of degree $d\ge2$, the one-variable reduction gives
a matrix in $M_{d-1}(k[z^{-1}])$ whose leading matrix is multiplication by
$p$ on $k[s]/(p')$. Thus its stable lattice has as leading spectrum the
critical values of $p$, also when those values repeat. For the interior
module, Lemma~\ref{lem:formal} supplies the diagonal basis required in
Corollary~\ref{cor:face-lattice}. These are all the local facts needed below;
no general formal-normal-form theorem is required.

Let $\Bcal$ be the closed homogeneous system satisfied by the boundary vector
(reduced face moments, endpoint exponentials, $1$), $\Tcal_\partial$ its tensor
category and $G_\partial$ its Galois group.

\begin{proposition}\label{prop:faces}
Suppose $G\supseteq\SL_\mu$, $\mu\ge2$, and that the interior module
has the formal diagonalization of Lemma~\ref{lem:formal}. If $\End^0(A)$
belongs to $\Tcal_\partial$, then there is a face $e$ with $d_e\ge2$ such that
every $c_i-c_j$ is a difference of two critical values of $p_e$. In particular
\textup{(F)} implies $\End^0(A)\notin\Tcal_\partial$.
\end{proposition}
\begin{proof}
The Galois group of $\End^0(A)$ is $\PGL_\mu$, so there is a surjection
$\rho:G_\partial\to\PGL_\mu$ through which $G_\partial$ acts on
$\mathfrak{sl}_\mu$ by $\operatorname{Ad}\circ\rho$. The unipotent radical dies,
so $\rho$ factors through $G'=\Gal(\Bcal^{\rm ss})\subset\prod_e\GL(W_e)\times(\text{torus})$,
$W_e$ the solution space of $H_{p_e}^{\rm ss}$. Write
$\Lie G'=\mathfrak z\oplus\mathfrak s_1\oplus\dots\oplus\mathfrak s_r$. Since
$\mathfrak{sl}_\mu$ is simple, $\ker d\rho$ contains $\mathfrak z$ and all simple
ideals but one, $\mathfrak s$; as $\ker d\rho$ is $\operatorname{Ad}(G')$-stable,
so is $\mathfrak s$, and $d\rho:\mathfrak s\to\mathfrak{sl}_\mu$ is a
$G'$-equivariant isomorphism. The projections
$\mathfrak s\to\mathfrak{gl}(W_e)$ are $G'$-equivariant and each is injective or
zero; they are not all zero because the remaining factor is abelian. For an
$e$ with injective projection, the $G_\partial$-module $\mathfrak{sl}_\mu$ embeds
in $\End(W_e)$. Using the covariant horizontal-fibre equivalence and the trace dualities
noted above, this gives a differential-module embedding
\[
 \End^0(A)\hookrightarrow\End(H_{p_e}^{\rm ss}).
\]
For the face module the leading spectrum is the set of critical values of
$p_e$. Corollary~\ref{cor:face-lattice}, after extension to $K_\infty$,
therefore makes every $c_i-c_j$ a difference of two such critical values.
This contradicts (F).
\end{proof}

\begin{corollary}[Intrinsic, spectral, and rank tests]\label{cor:boundary-tests}
The full comparison needs the intrinsic exclusion
$\End^0(A)\notin\Tcal_\partial$. Under the hypotheses of
Proposition~\ref{prop:faces}, either (F) or the inequalities
\[
 d_e-1<\mu\qquad\text{for every face with }d_e\ge2
\]
certifies this exclusion. The rank test is automatic for straight faces
in class (W) when $\min(a,b)\ge3$.
\end{corollary}
\begin{proof}
The proof of Proposition~\ref{prop:faces} produces an embedding into
$\End(H_{p_e}^{\rm ss})$ for one single face if the exclusion fails.
Its dimensions would require $\mu^2-1\le(d_e-1)^2$, impossible when
$d_e-1<\mu$. For straight faces $d_e\le\max(a,b)$ and
$\max(a,b)-1<(a-1)(b-1)$. No comparison merely with the dimension of a
boundary generating vector would control its whole tensor category;
the single-face reduction is indispensable.
\end{proof}

\section{The saddle lemma}

Let $\Ncal=\Span_F\{1,\ \text{reduced face moments},\ \text{endpoint exponentials}\}$.

\begin{lemma}\label{lem:saddle}
Assume \textup{(G1)--(G3)}, $\mu\ge2$, and \textup{(S)} or \textup{(S$^*$)}. Then
$I_D(dx\wedge dy)\notin\Ncal$.
\end{lemma}
\begin{proof}
Suppose $P(z)I_D(dx\wedge dy)=\sum_jR_j(z)g_j$ with $0\ne P$, $R_j\in\C[z]$ and
$g_j$ among the generators. By Lemma~\ref{lem:phase-density}(b), the inverse Laplace transforms of
the face generators have algebraic densities on intervals free of the
finitely many face-critical, vertex and zero values; endpoint
exponentials and $1$ give point masses.  The compactly supported
distributions are determined by their Laplace transforms: restrict an
identically zero entire transform to the imaginary axis and apply Fourier
uniqueness. Hence on such an interval the analytic density
$\rho=\rho_{D,1}$ of $I_D(dx\wedge dy)$ satisfies:
$g=P(-\partial_t)\rho$ is algebraic over $\C(t)$. Under (S) this applies to
$(c,c+\varepsilon)$ for small $\varepsilon>0$.

\emph{Local form under (S).} By the real-analytic Morse lemma there are local
coordinates with $q=c+uv$, $dx\wedge dy=J\,du\wedge dv$,
$J(0)^2=|\det\operatorname{Hess}q(P_0)|^{-1}$. Take a box
$\{|u|,|v|\le\delta\}$ on which the multiplicity of $D$ is $w$. After shrinking $\delta$ the edges of the box are transverse to the levels near
$c$ and its corners have levels $c\pm\delta^2\ne c$. Outside the open
box the level curves near level $c$ meet neither a critical point (distinct
critical values) nor a tangency or vertex of $\partial D$ (by (S)), so that
contribution to $\rho$ is analytic at $c$. Inside, with $s=t-c$,
\[
 \rho_{\rm box}(s)=\pm w\int_{|s|/\delta\le|u|\le\delta}J(u,s/u)\frac{du}{|u|}
 =\pm w\bigl(-2j(s)\log s+\text{analytic}\bigr)\quad(0<s<\delta^2),
\]
where $J=\sum J_{\kappa\lambda}u^\kappa v^\lambda$ and $j(s)=\sum_\kappa J_{\kappa\kappa}s^\kappa
=\frac1{2\pi i}\oint_{|u|=r}J(u,s/u)\frac{du}u$; the terms with
$\kappa\ne\lambda$ integrate to convergent power series in $s$. Since
$dx\wedge dy/dq=-J\,du/u$ on $C_t$, $j$ is $\mp\frac1{2\pi i}$ times the period
$h(t)=\int_{\nu(t)}dx\wedge dy/dq$ over the vanishing cycle, and $j(0)=J(0)\ne0$.
Thus $\rho$ continues around $c$ with variation a nonzero constant times $h$,
which is (S$^*$).

\emph{Conclusion from (S$^*$).} Write the variation as $\lambda h$, $\lambda\ne0$. The
vanishing period $h$ is fixed by the local monodromy, so $N$ turns around
$c_i$ change $\rho$ by $N\lambda h$. The germ $g$ continues with $\rho$ and
remains algebraic, so for some $N\ge1$ it returns to itself; therefore
$N\lambda P(-\partial_t)h=0$ near $c_i$ and $h$ extends to an entire function. So $h$ is
single valued on $S$, i.e.\ $\int_{(g-1)\nu_i}dx\wedge dy/dq=0$ for all
$g\in\pi_1(S)$. As in Lemma~\ref{lem:injective} the $(g-1)\nu_i$ span $H_1$
($\nu_i\ne0$ is not invariant, by (G3) and $\mu\ge2$), so the period over $\nu_i$
itself vanishes, contradicting (G2).
\end{proof}

\section{Proof of the linear theorem}

For (W),(M), Propositions~\ref{prop:geometry} and~\ref{prop:irred} give
irreducibility of $\Hq\otimes F$, independently of (R),(Q),(F).
Lemma~\ref{lem:saddle} supplies nonzero detection under (S) or (S$^*$);
Lemma~\ref{lem:extremum} supplies it under (E). Apply
Proposition~\ref{prop:linear-criterion}. The combined system has no finite
pole except zero by Lemma~\ref{lem:normal} and the one-variable boundary
reduction, so the same proposition proves the value assertion for every
$\xi\in k^\times$.

Specializing the Laurent Stokes identity is legitimate at every such $\xi$.
Its boundary term is in $\Vcal_{\partial,\xi}$, so linear comparison forces
all remainder coefficients to vanish if the integral lies in that span.
The specialized independence part of Lemma~\ref{lem:normal} identifies this
with polynomial twisted exactness. Conversely exactness gives membership
by Stokes. If $r\in\Span_k B$ is nonzero, its remainder is the same nonzero
constant vector at every $\xi$; since $k\subset\Vcal_{\partial,\xi}$, its
integral is transcendental over $k$. This proves Theorem~\ref{thm:linear}.

\section{Proof of Theorem \ref{thm:main}}

(i) is Lemma~\ref{lem:normal}. For (ii): integrating the certificates of
$qm$ gives $M'=AM+b$ with $b_m=\int_{\partial D}e^{zq}(P_{qm}\,dy-Q_{qm}\,dx)\in\Ncal$.
The actual one-column criterion, Theorem~\ref{thm:criterion}, requires:
(1) $G\supseteq\SL_\mu$, which is Proposition~\ref{prop:SL};
(2) $\End^0(A)\notin\Tcal_\partial$, which is the assumed intrinsic
exclusion or follows from Corollary~\ref{cor:boundary-tests};
(3) some $M_m\notin\Ncal$, which is Lemma~\ref{lem:saddle} or
Lemma~\ref{lem:extremum}, since $1\in B$.
Hence the $M_m$ are algebraically independent over $F(\Ncal)=K_\partial$.

(iii) The vector (boundary coordinates, $M$) consists of $E$-functions
(Theorem~\ref{thm:boundary-system}) and satisfies a homogeneous linear system over $k(z)$
whose only finite pole is $z=0$: for $M$ by Lemma~\ref{lem:normal}, for the
faces by its one-variable case. Let $d$ be the transcendence degree of
$K_{\partial,0}$ over $k(z)$.  Since
$K_{\partial,0}\subset K_\partial=\C K_{\partial,0}$, the algebraic
independence in part (ii) implies algebraic independence over
$K_{\partial,0}$ itself.  Hence the combined boundary-and-moment field
has transcendence degree $d+\mu$ over $k(z)$. Beukers' form of Siegel--Shidlovskii
\cite[Theorem~1.1, p.~370]{Beukers}, applied first to the boundary vector
and then to the combined vector, gives the numerical degrees $d$ and
$d+\mu$ at every $\xi\in k^\times$. Their difference is $\mu$.
The one-variable normal forms have only powers of $z$ as denominators, so
these reduced boundary values generate the stated face-value field at
all such $\xi$.

(iv) Specialize (i) at $z=\xi$: the boundary term lies in $K_{\partial,\xi}$,
so algebraicity forces all $a_{r,m}(\xi)=0$ by (iii), which gives the exactness;
conversely exactness gives membership by Stokes. \qed

\subsection{Quantitative specialization}\label{sec:quantitative}
The following quantitative consequence uses the recent general
$E$-function estimate of Adamczewski and Faverjon; the estimate itself is
not a new transcendence theorem of this paper.

\begin{corollary}[A measure for the actual moments]\label{cor:measure}
Assume Theorem~\ref{thm:main}. Choose a finite closed boundary vector
$B(z)$ as in Theorem~\ref{thm:boundary-system}, and put
$\tau=\mu+\trdeg_{k(z)}K_{\partial,0}$. Fix $\xi\in k^\times$.
There is $C_2>0$, and for each integer $d\ge1$ there is $C_1(d)>0$,
such that for every integer-coefficient polynomial $P$ of degree at most
$d$ in the coordinates of $B$ and $M$,
\[
 P(B(\xi),M(\xi))\ne0
 \quad\Longrightarrow\quad
 |P(B(\xi),M(\xi))|\ge C_1(d)H(P)^{-C_2d^\tau}.
\]
Here $H(P)$ is the maximum absolute coefficient. The nonvanishing
condition holds whenever $P(B(\xi),X)$ is not the zero polynomial in
$X$. In particular it holds for every nonzero polynomial in the moment
coordinates alone. The constants may depend on the fixed system and
$\xi$; this general algebraic-data estimate leaves the constants unspecified.
\end{corollary}
\begin{proof}
The closed combined vector $(B,M)$ consists of $E$-functions, has
functional transcendence degree $\tau$, and its system is regular at
$\xi$. Apply \cite[Theorem~1.1, case (E)]{AdamczewskiFaverjonMeasures}.
For degrees at most $d$, take the minimum of its finitely many
degree-dependent positive constants. The final assertion follows from
independence over $K_{\partial,\xi}$ in Theorem~\ref{thm:main}(iii).
\end{proof}

\begin{corollary}[Effective measures for selected real moments]\label{cor:selected-measures}
Take nonzero rational $\xi$ and $k$ distinct basic interior moments
$\theta_i=M_i(\xi)$ whose rescaled functions $M_i(\xi z)$ have certified
strict rational $E$-data. Fix a positive rational $\varepsilon$.
Under Theorem~\ref{thm:linear}, one can compute $c>0$ such that
\[
 |h_0+\textstyle\sum_{i=1}^k h_i\theta_i|\ge c H^{-k-\varepsilon},
 \qquad 0\ne h\in\Z^{k+1},\quad H=\max_i|h_i|.
\]
Under Theorem~\ref{thm:main}, for each $d\ge1$ one can compute $c_d>0$
such that every nonzero integer polynomial of total degree at most $d$
satisfies
\[
 |P(\theta_1,\ldots,\theta_k)|\ge c_d H(P)^{-(\binom{k+d}{d}-1)-\varepsilon}.
\]
\end{corollary}
\begin{proof}
The boundary span contains $1$, so linear comparison gives rational
independence of $1,\theta_1,\ldots,\theta_k$. Full comparison gives independence
of all $\binom{k+d}{d}$ monomials, including $1$. Apply
\cite[Theorem~2 and Corollary~6]{CFRsharp} to the selected values and
their products. The effective theorem for certified strict data
\cite{EffectiveCFR} computes the constants. Here the data comprise a
differential equation, initial Taylor terms and geometric bounds for
divided-power coefficients and their simultaneous denominators.
For rational polynomial parametrizations of the integration cubes these
bounds follow by expanding the polynomial phase and integrating monomials:
a common coefficient denominator to the $n$th power and a fixed number of
factors $\operatorname{lcm}(1,\ldots,An+B)$ suffice through order $n$.
\end{proof}
For the elliptic pair the exponents before $\varepsilon$ are $2,5,9$ in
degrees one, two and three. More generally, adjoining selected boundary
values $b$ to $k$ moments independent over $\Q(b)$ gives monomial rank
$\sum_{j=0}^d\binom{k+j-1}{j}D_b(d-j)$, where $D_b(l)$ is the rational
rank of boundary monomials through degree $l$. This follows by collecting
terms of each interior multidegree. Corollary~\ref{cor:measure} also covers
algebraic data outside the rational selected-value assertion.

General algorithms for algebraic relations among $E$-function values
already exist \cite{AdamczewskiFaverjonRelations}. Here the geometric
comparison identifies the relations in a concrete boundary-relative
form, and the Laurent remainder is a direct finite certificate for a
given amplitude. The recent solution of the ordinary differential
Ritt problem \cite{FangFreitagHarrisonTrainor} provides a separate
decidability result for differential prime components. It does not
identify the solution selected by an integration chain or replace the
arithmetic specialization argument. We use no unimplemented
component-selection algorithm in the comparison theorem.

\section{The rank-six example}\label{sec:example}

Let $q=x^4+y^3+xy-y$, so $(a,b)=(4,3)$, $\mu=6$,
$B=\{1,x,x^2,y,xy,x^2y\}$, and $D$ the triangle of Example~\ref{ex:intro}.
The following are exact computations (script supplied).
\begin{itemize}[leftmargin=1.6em]
\item \emph{Connection.} $A=A_0+A_1/z$ with
 $\det(t-A_0)$ proportional to
 \[
 \chi(t)=1289945088\,t^6-573308928\,t^4+83980800\,t^3+83854656\,t^2+5477429\,t-4197429.
 \]
 The same polynomial is obtained independently as the resultant eliminating
 the critical points.
\item \emph{(M) and the stronger (Q), hence (R).} $\chi$ is irreducible over $\Q$; modulo $7$ it
 factors with degrees $(1,5)$ and modulo $31$ with degrees $(1,2,3)$. A
 transitive group of degree $6$ containing a $5$-cycle is primitive, and with
 a transposition (the cube of the second Frobenius) it is $S_6$. Given a
 relation $\sum a_i c_i=0$ with rational $a_i$, applying a transposition
 and subtracting yields $(a_i-a_j)(c_i-c_j)=0$. Thus all $a_i$ are equal;
 a relation among the differences has coefficient sum zero and is trivial.
\item \emph{(S).} The critical points are $x=1-3y^2$ with
 $-108y^6+108y^4-36y^2+y+4=0$. Write $f(y)$ for this sextic. Sturm counts give exactly two real roots, one in
 $(-\tfrac{420}{1000},-\tfrac{419}{1000})$ and one in
 $(\tfrac{722}{1000},\tfrac{723}{1000})$. On the critical locus
 $\det\operatorname{Hess}q=72x^2y-1=-f'(y)$, and $f'$ has no root in either
 interval, with $f'>0$ on the first and $f'<0$ on the second. So the first root
 gives a saddle $P_0\approx(0.471644,-0.419665)$, $c=q(P_0)\approx0.197305$,
 and the second does not. The polynomials $x-\tfrac{y+1}2$ and
 $1-\tfrac{y+1}2-x$ with $x=1-3y^2$ have no root on the first interval and are
 positive there, so $P_0$ is interior to $D$.
\item \emph{(F) and the rest of (S)} hold by Corollary~\ref{cor:polygon} with
 $k_0=\Q$, since $[\Q(c):\Q]=6\ge4$.
\end{itemize}
For reproducibility, writing $\bar\chi_p$ for the monic reduction modulo $p$,
\begin{align*}
 \bar\chi_5&=t^6-t^4+2t^2-2t+2,\\
 \bar\chi_7&=(t+3)(t^5-3t^4+3t^2+3t+2),\\
 \bar\chi_{31}&=(t-14)(t^2+8t+10)(t^3+6t^2-14t+1).
\end{align*}
The displayed factors modulo $7,31$ are irreducible and squarefree.
Irreducibility modulo $5$ is certified by
\[
 \gcd(\bar\chi_5,t^{5^2}-t)=\gcd(\bar\chi_5,t^{5^3}-t)=1,
 \qquad t^{5^6}\equiv t\pmod{\bar\chi_5}.
\]
All these are exact polynomial computations in the accompanying certificate.
The supplementary exact checks give
$\operatorname{tr}(A_0^k(A_1+I))=0$ for $0\le k\le5$.
Since $A_0$ has simple spectrum, the Vandermonde matrix in its eigenvalues
shows that all six diagonal entries of $A_1$ in its eigenbasis are $-1$.
Thus the six powers in Lemma~\ref{lem:formal} are exactly $-1$.

The exact checks are run by \texttt{make test}. No numerical quadrature
or asymptotic fitting is used to certify the hypotheses.

\subsection{Twelve moments on two actual polygons}\label{sec:two-polygons}

Keep the phase $q$, the ordered basis $B$, and the positively oriented
triangle $D$ of \cref{ex:intro}. Add the positively oriented rectangle
\[
 R=[-29/50,-11/20]\times[71/100,37/50].
\]
For $S=D,R$ let $U_S$ be the six integrals of $m e^{zq}\,dx\,dy$ on
$S$, in basis order $m\in B$. Parametrize each of the seven oriented
edges by $\gamma_e(s)=v_e+s(v'_e-v_e)$ for $0\le s\le1$.
Write $p_e=q\circ\gamma_e$ and $d_e=\deg p_e$. Let $B_\partial$ consist of
the vertex exponentials $e^{zq(v)}$ and
\[
 J_{e,j}(z)=\int_0^1s^j e^{zp_e(s)}\,ds,\qquad 0\le j\le d_e-2 .
\]
Repeated coordinates may be retained. Set $K=\C(z)(B_\partial)$ and
$K_\xi=\Qbar(B_\partial(\xi))$.

\begin{theorem}[Two polygons for the rank-six phase]\label{thm:two-polygons}
The twelve entries of $(U_D,U_R)$ are algebraically independent over $K$.
At each nonzero algebraic $\xi$, the twelve values are algebraically
independent over $K_\xi$.
\end{theorem}

We first give the joint-column argument used in the proof. This abstracts
the local argument in the authors' worked rank-two example
\cite{TwoChainNote}.
\begin{lemma}[Several forced columns]\label{lem:several-forced}
Let $K$ be a differential field of meromorphic germs at zero with constants
$\C$. Suppose the homogeneous system $Y'=AY$ over $K$ has group
containing $\SL_n$ in its standard action, $n\ge2$, and has no nonzero
meromorphic solution vector at zero. Let $U$ have $r$ prescribed meromorphic
columns with $U'-AU$ over $K$. If $U\lambda\notin K^n$ for every
$0\ne\lambda\in\C^r$, all $nr$ entries of $U$ are algebraically
independent over $K$.
\end{lemma}
\begin{proof}
In the joint Picard--Vessiot field, an automorphism sends a fundamental
matrix $Y$ to $Yg$ and sends $U$ to $U+YC$. Restricting to the
homogeneous field gives a translation kernel $T$, an additive vector
subspace of $\Hom(\C^r,\C^n)$ stable under the left action of the
homogeneous group. Complete reducibility and the scalar endomorphisms
of the standard $\SL_n$-module give $T=\C^n\otimes W$ with
$W\subseteq(\C^r)^*$. If $W$ is proper, choose a nonzero $\lambda$
annihilated by $W$. The cocycle $g\mapsto C\lambda$ then descends to
the homogeneous group, whose identity component is reductive since
it lies between $\SL_n$ and $\mathrm{GL}_n$. By \cref{lem:affine-cocycle}
one can subtract $Yc$, $c\in\C^n$, from $U\lambda$ to obtain an invariant
$a\in K^n$. Thus $Yc=U\lambda-a$ is meromorphic, so $c=0$. This
contradicts the hypothesis on $\lambda$. Full translations send $U$ to
$U+YC$ for every constant matrix $C$. Their images are Zariski dense
in matrix space over the joint field because $Y$ is invertible and $\C$
is infinite. A polynomial relation over $K$ must therefore vanish identically.
\end{proof}

\begin{proof}[Proof of \cref{thm:two-polygons}]
Both polygons have the same homogeneous matrix $A_0+A_1/z$ computed
above. To obtain the forcing in row $i$ on either polygon, take the
Stokes primitive $\beta_i=P_i\,dy-Q_i\,dx$ from the reduction of $q m_i$.
Sum the integrals on its oriented edges with polynomial amplitude
$P_i(\gamma_e)(v'_{e,y}-v_{e,y})-Q_i(\gamma_e)(v'_{e,x}-v_{e,x})$.
One-variable Stokes reduces each amplitude to the displayed edge moments
and endpoint exponentials over $\Q[z,z^{-1}]$. This follows by integrating
$(s^j e^{zp_e})'$ and dividing by $z$ times the leading coefficient of $p'_e$.
The same reduction for $p_e(s)s^j$ gives the closed boundary system.
The upper system for the twelve moments and the boundary subsystem
therefore have no finite pole outside zero. Polygon parametrizations
over $\Q$ (or a triangulation followed by polynomial square
parametrizations) give actual $E$-functions as in \cref{thm:boundary-system}.

The previously verified homogeneous group contains $\SL_6$. On every
edge of either polygon $d_e\le4$, so each face block has rank at most
three after removal of its endpoint extensions. The single-face reduction
in \cref{prop:faces,cor:boundary-tests} excludes the interior adjoint from
the tensor category generated by the entire boundary vector. The group
over $K$ still contains $\SL_6$ by the restriction argument in
\cref{thm:criterion}. Write $\Ncal$ for the $\C(z)$-span of $1$ and
$B_\partial$.

We show that the first coordinate of every nonzero complex combination
$\lambda_D U_D+\lambda_R U_R$ lies outside $\Ncal$. The positive root
$y_*$ of the critical-point equation lies in $(722/1000,723/1000)$,
and $x_*=1-3y_*^2$ puts $(x_*,y_*)$ strictly inside $R$.
The Hessian has leading entry $12x^2>0$ and determinant
$72x^2y-1>0$ throughout $R$. Strict convexity makes this critical
point the unique minimum on $R$, with value $m_*$ strictly below all its
boundary values. On $R$ we also have
\[
 q\le (29/50)^4+(37/50)^3-(11/20)(71/100)-71/100<-1/2.
\]
On $D$, $0\le x\le1$ and $-1\le y\le0$, so $q\ge x^4-x
\ge-3/4^{4/3}>-1/2$. All seven edges have minimum strictly above $m_*$.
If $\lambda_R\ne0$, the rectangle integral at $z=-t$, $t\to+\infty$,
has leading term
\[
 \frac{2\pi}{t\sqrt{\det\operatorname{Hess}q(x_*,y_*)}}e^{-tm_*}.
\]
The triangle, all edge and vertex coordinates, and the constant $1$
are exponentially smaller, even with rational prefactors. This proves
detection for every such combination. If $\lambda_R=0$, use the
interior saddle of $D$ in \cref{sec:example}. Its value has degree six.
The vertex values are rational, and each face critical value has degree
at most three, including on the four new edges. The proof of
\cref{lem:saddle} therefore detects this saddle against the full $\Ncal$.
In both cases the forcing is in $\Ncal^6$. The differential-module
quotient argument in \cref{thm:criterion} now gives
$\lambda_D U_D+\lambda_R U_R\notin K^6$.

In basis order $1,x,x^2,y,xy,x^2y$ the residue $A_1$ is lower triangular
with diagonal $-(7,10,13,11,14,17)/12$. For any meromorphic homogeneous
solution with leading term $z^k v$, $v\ne0$, comparison at order
$z^{k-1}$ gives $A_1v=kv$ with $k\in\Z$. The listed eigenvalues
exclude this. The actual boundary field consists of meromorphic germs
and both actual columns are entire. Lemma~\ref{lem:several-forced} gives
functional independence. Over $\Qbar(z)$ the combined vector consequently
has transcendence degree twelve higher than the boundary vector. Apply
the ordinary-point Siegel--Shidlovskii theorem to the two closed
$E$-systems at the same $\xi$, exactly as in \cref{thm:main}(iii).
Subtracting the two value transcendence degrees proves the assertion.
\end{proof}

For nonzero rational $\xi$, the proof of \cref{cor:selected-measures}
also applies to these rational polygon data. For integer polynomials of
degree at most $d$ in the twelve values, their monomials have rational
rank $\binom{12+d}{d}$. The exponent in the lower bound is therefore
$\binom{12+d}{d}-1+\varepsilon$. The numerical constants computed below
for the single elliptic triangle belong to that different tuple.

\section{The elliptic triangle and the continuation alternative}\label{sec:elliptic-example}
Fix the counterclockwise triangle
\[
 D=\operatorname{conv}\{(-1/2,-1),(1/2,0),(-1/2,1)\}
 =\{-1/2\le x\le1/2,\ |y|\le1/2-x\},
\]
and
\[
 q=y^2-x^3+3x,\qquad
 M_j=\int_Dx^j e^{zq}\dd x\dd y\quad(j=0,1).
\]
A polynomial parametrization is
$\Phi(u,v)=(u-1/2,(1-u)(2v-1))$, with Jacobian $2(1-u)$.

For $\beta=P\,dy-Q\,dx$, one has
\[
 d_z\beta=(L_xP+L_yQ)\,dx\wedge dy,
\quad L_x=\partial_x+3z(1-x^2),\quad L_y=\partial_y+2zy.
\]
The operators act in separate variables. Their one-variable quotients have
bases $1,x$ and $1$, respectively; both operators are injective on
polynomials. Tensoring the two one-variable complexes proves
\begin{equation}\label{eq:ranktwo}
 \Hq=F_0[dx\wedge dy]\oplus F_0[x\,dx\wedge dy].
\end{equation}
In particular the rank is exactly two, not merely at most two.

The explicit reduction recurrences are
\begin{align}
 [x^i y^j]&=-\frac{j-1}{2z}[x^i y^{j-2}] &&(j\ge1),\label{eq:yrec}\\
 [x^{m+2}]&=[x^m]+\frac{m}{3z}[x^{m-1}] &&(m\ge0),\label{eq:xrec}
\end{align}
with the zero-coefficient terms omitted. Each use records a polynomial
primitive. Hence every $r\in k[x,y]$ has a unique remainder
$a_r(z)+b_r(z)x$, with $a_r,b_r\in k[z,z^{-1}]$, and an identity
\begin{equation}\label{eq:elliptic-normal}
 r=a_r+b_rx+L_xP_r+L_yQ_r,
 \qquad P_r,Q_r\in k[z,z^{-1},x,y].
\end{equation}

Let
\[
 C=\begin{pmatrix}0&2\\2&0\end{pmatrix},\qquad
 D_0=\begin{pmatrix}-5/6&0\\0&-7/6\end{pmatrix},\qquad A=C+D_0/z.
\]
The following are identities of polynomial forms, with Laurent coefficients
in $z$:
\begin{align}
 q\,dx\wedge dy
 &= -\frac5{6z}\,dx\wedge dy+2x\,dx\wedge dy+d_z\beta_0,\\
 qx\,dx\wedge dy
 &=2\,dx\wedge dy-\frac7{6z}x\,dx\wedge dy+d_z\beta_1,\label{eq:explicit-beta}
\end{align}
where
\[
 \beta_0=\frac{x}{3z}\,dy-\frac{y}{2z}\,dx,
 \qquad
 \beta_1=\frac{x^2-2}{3z}\,dy-\frac{xy}{2z}\,dx.
\]
Define actual face integrals
\[
 B_{x,j}=\int_{\partial D}x^je^{zq}\,dy,
 \qquad
 B_{y,j}=-\int_{\partial D}x^jye^{zq}\,dx.
\]
Then
\begin{equation}\label{eq:elliptic-system}
 \binom{M_0}{M_1}'
 =\begin{pmatrix}-5/(6z)&2\\2&-7/(6z)\end{pmatrix}\binom{M_0}{M_1}
 +\frac1z\binom{B_{y,0}/2+B_{x,1}/3}
 {B_{y,1}/2+B_{x,2}/3-2B_{x,0}/3}.
\end{equation}
This is obtained by integrating \eqref{eq:explicit-beta}, not by choosing
an isomorphic abstract connection and then normalizing a solution.

\subsection{A finite actual boundary field}
Put
\[
 p(x)=-x^3+x^2+2x+\tfrac14,
 \quad P_j(z)=\int_{-1/2}^{1/2}x^j e^{zp(x)}\dd x,
 \quad Q_0(z)=\int_{-1}^{1}e^{z(y^2-11/8)}\dd y,
\]
and $E_a=e^{-3z/8}$, $E_b=e^{11z/8}$. Parametrizing the three oriented
edges gives
\begin{equation}\label{eq:face-identities}
 B_{x,j}=2P_j-(-1/2)^jQ_0,
 \qquad B_{y,j}=P_j-2P_{j+1}.
\end{equation}
The one-variable reductions imply
\begin{equation}\label{eq:boundary-field}
 K_{\partial,0}=k(z)(P_0,P_1,Q_0,E_a,E_b).
\end{equation}
Indeed the two slanted faces have the same phase $p$; their arbitrary
polynomial amplitudes reduce to $P_0,P_1$ and endpoints. The vertical
quadratic amplitudes reduce to $Q_0$ and endpoints.

For completeness, a closed boundary system is
\begin{align}
 P_0'&=\left(\frac{17}{36}-\frac1{3z}\right)P_0+
       \frac{14}{9}P_1+\frac{E_b+5E_a}{18z},\\
 P_1'&=\left(\frac{28}{27}+\frac1{9z}\right)P_0+
       \left(\frac{163}{108}-\frac2{3z}\right)P_1+
       \frac{-53E_b+41E_a}{108z},\\
 Q_0'&=\left(-\frac{11}{8}-\frac1{2z}\right)Q_0+\frac{E_a}{z},
 \qquad E_a'=-\tfrac38 E_a,\quad E_b'=\tfrac{11}{8}E_b.
\end{align}
For example, $P_2=(2P_1+2P_0)/3-(E_b-E_a)/(3z)$, so
\eqref{eq:elliptic-system} closes with this boundary vector. The only
finite pole of the combined rational system is zero.

\subsection{The actual normalization at zero}
The face forcing in \eqref{eq:elliptic-system} is $b(z)/z$ with $b$ entire.
Writing $M=\sum v_mz^m$, $b=\sum b_mz^m$, its holomorphic solution obeys
\[
 (mI-D_0)v_m=Cv_{m-1}+b_m,\qquad v_{-1}=0.
\]
Every $mI-D_0$, $m\ge0$, is invertible. Thus there is at most one
holomorphic solution at zero with these actual forcing functions. The
integral supplies it, with
\[
 M_0(0)=1,\qquad M_1(0)=-\tfrac16.
\]
This supplies a second, independent check that no unspecified homogeneous
solution has been added to the actual column.

\subsection{The actual continuation}
On the regular phase fibre $y^2=x^3-3x+t$, the convention
$dq\wedge\alpha=dx\wedge dy$ gives $\alpha=-dx/(2y)$.

\begin{lemma}[Continuation for the elliptic triangle]\label{lem:elliptic-continuation}
The density germ of $M_0$ just to the right of $t=0$ satisfies $(S^*)$.
\end{lemma}
\begin{proof}
We verify a nonzero elliptic monodromy variation of the actual density germ.
Put $f(x)=-x^3+3x$, let $r_2(s)\in(-1,1)$ be its middle inverse branch
for $-2<s<2$, and let $c(t)$ be the inverse branch of $p$ beginning at
$c(0)\in(-1/5,0)$. Set $a(t)=1/2-c(t)$. Coarea on the triangle gives,
near zero,
\begin{equation}\label{eq:actual-density}
 \rho(t)=\int_{-a(t)}^{a(t)}
 \frac{dy}{3(1-r_2(t-y^2)^2)}.
\end{equation}
Here $p'(x)=-3x^2+2x+2$ is positive on $[-1/5,1]$.
Moreover $p(-1/5)<0<p(0)$ and $p(4/5)<2<p(1)$, so $c(t)$ is a
single real-analytic branch for $0\le t\le2$, with
$c(0)\in(-1/5,0)$ and $c(2)\in(4/5,1)$. For
$|y|\le|a(t)|$ one has
\[
 f(c(t))=t-a(t)^2\le t-y^2\le t<2,
 \qquad f(c(t))>-2.
\]
Thus the middle inverse branch is regular on this moving segment for
$0<t<2$. Writing the signed integral on the fixed interval as
\[
 a(t)\int_{-1}^1
 \frac{ds}{3(1-r_2(t-a(t)^2s^2)^2)}
\]
proves real analyticity and hence local holomorphic continuation along
that interval. At $t=11/8$ one has $c(t)=1/2$, so the endpoints meet,
but the displayed expression is analytic and zero there. This specifies
the continuation through that otherwise excluded boundary value. Near
$t=2$, $a(t)<0$ and $a(2)\ne0$, and both endpoints are unramified.

Write $\varepsilon=2-t$ and $r_2(t-y^2)=1-v$. Since
$f(1-v)=2-3v^2+v^3$, near the node the integrand is
\[
 \frac1{2\sqrt3\sqrt{\varepsilon+y^2}}+O(1).
\]
Choose a fixed $b>0$ smaller than $|a(2)|$. The outer parts
$|y|\ge b$ extend holomorphically to $t=2$; on $|y|\le b$ the remainder
in the displayed expansion is uniformly bounded for $\varepsilon>0$.
Since the integration orientation is reversed near $2$, it follows that
\begin{equation}\label{eq:audited-log-coefficient}
 \rho(t)=\frac{1}{2\sqrt3}\log(2-t)+O(1)
 \qquad(t\to2^-).
\end{equation}
The local geometry makes the corresponding variation precise. Put
$v=1-x$ and $u=v\sqrt{3-v}$. Then $q-2=y^2-u^2$ near the node, so a
nearby local fiber is an annulus. The path outside a small nodal
neighborhood and its two endpoints return under a sufficiently small
loop. Its variation lies in the one-dimensional cycle space of that
annulus. The coefficient in \eqref{eq:audited-log-coefficient} proves it
is nonzero. The local core cycle $\delta_+$ is fixed by this nodal
monodromy (equivalently by its Dehn twist). Consequently
\[
 (T_+-I)\rho=c_*h_+(t),\qquad c_*\ne0,
 \quad h_+(t)=\int_{\delta_+}\frac{dx}{2y},
 \quad T_+h_+=h_+.
\]
This is also the local annulus proof of the Picard--Lefschetz formula in
this case; the nonzero coefficient has just been checked on the actual
path by \eqref{eq:actual-density}.

The variation is a nonzero constant multiple of the required
Gelfand--Leray vanishing period; the common sign is immaterial.
\end{proof}

\begin{remark}
This is continuation of a regular density germ, not a claim that the
original compactly supported density is nonzero outside $q(D)=[-11/8,11/8]$.
\end{remark}

\subsection{Verification of the comparison hypotheses}
The phase has $(a,b)=(3,2)$ and its two critical values are $-2,2$.
Thus (M) holds and (Q) is automatic. For a slanted edge put
$\beta=7\sqrt7/27$. The substitution $x=1/3+(\sqrt7/3)s$ gives
\[
 p(x)=\frac{107}{108}+\beta(-s^3+3s).
\]
Its critical values are $107/108\pm2\beta$, so their nonzero differences
are $\pm4\beta$, whereas the interior differences are $\pm4$.
Since $\beta^2=343/729\ne1$, these do not agree. The vertical quadratic
face has only one critical value, so it also satisfies (F).
Lemma~\ref{lem:elliptic-continuation} supplies $(S^*)$, although the saddle
$(1,0)$ lies outside the triangle and (S) fails.

\begin{corollary}[Elliptic functional and numerical comparison]
\label{thm:intro-elliptic}\label{thm:elliptic-main}\label{thm:values}
For this triangle and phase, $M_0,M_1$ are algebraically independent over
$\C(z)(P_0,P_1,Q_0,E_a,E_b)$. At every nonzero algebraic $\xi$, their values
are algebraically independent over the corresponding fixed-face value
field. Every polynomial amplitude has the unique remainder
\eqref{eq:elliptic-normal}, and its value is algebraic over the face-value
field exactly when its specialized polynomial twisted class is zero.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:main}, using the verifications above. The formulas
\eqref{eq:explicit-beta}--\eqref{eq:boundary-field} retain the actual
normalization and the finite generating boundary vector. Thus this is
also a specialization of the general proof, not just an abstract
identification of two homogeneous equations.
\end{proof}
\begin{theorem}[An elliptic measure at all heights]\label{thm:elliptic-heights}
For the actual moments in this section put $T_0=2$, $T_{j+1}=2^{T_j}$,
$\Lambda=h_0+h_1M_0(1)+h_2M_1(1)$, and $H=\max_i|h_i|$.
For every nonzero $h\in\Z^3$ one has
\[
 |\Lambda|>2^{-T_{2000}}H^{-5/2}.
\]
For $1\le H\le10^{100}$ the minimum of $H^{5/2}|\Lambda|$ is
$|M_1(1)|=0.01190037909\ldots$, attained only at $h=\pm(0,0,1)$.
For $H\ge T_{2000}$ the normalized form exceeds $11901/10^6$.
\end{theorem}
The proof and the finite certificates are given in Appendix~\ref{app:elliptic}.
In particular $119/10000$ is admissible in the two stated height ranges.
Whether it is admissible in the intervening range remains open.

\section{A noncoprime rank-three comparison}\label{sec:noncoprime}

The preceding geometric irreducibility proof uses coprime weights, but
coprimality is not necessary for every individual exponential module.
Consider
\[
 q=x^4+y^2+x,\qquad
 T=\operatorname{conv}\{(-1,-1),(0,-\tfrac12),(-\tfrac12,1)\}.
\]
\[
 U_j(z)=\int_T x^j e^{zq}\,dx\,dy\quad(0\le j\le2).
\]
Use the positive orientation and only the three specified edges.

\begin{theorem}\label{thm:noncoprime}
The three functions $U_0,U_1,U_2$ are algebraically independent over the
fixed-face field $K_\partial$. For every $\xi\in k^\times$ their values are
algebraically independent over $K_{\partial,\xi}$. Every polynomial amplitude
has a unique Laurent remainder in $1,x,x^2$, and its integral at $\xi$ is
algebraic over $K_{\partial,\xi}$ if and only if its two-form is polynomially
$(d+\xi\,dq\wedge)$-exact.
\end{theorem}

\subsection{Literal system and formal exponents}
The proof of Lemma~\ref{lem:normal} does not use coprimality. Applied to
$(a,b)=(4,2)$, it gives the free basis $1,x,x^2$ and a system
\begin{equation}\label{eq:rank-three-system}
 U'=AU+b,\qquad
 A=C+\frac{D_0}{z},\quad
 C=\begin{pmatrix}0&3/4&0\\0&0&3/4\\-3/16&0&0\end{pmatrix},\quad
 D_0=\operatorname{diag}(-3/4,-1,-5/4).
\end{equation}
In fact for $j=0,1,2$ the polynomial certificates are
\[
 qx^j=\sum_{l=0}^2 A_{jl}x^l+L_xP_j+L_yQ_j,
 \quad
 P_j=\frac{x^{j+1}}{4z}+\frac{3\delta_{j,2}}{16z},\qquad
 Q_j=\frac{x^jy}{2z}.
\]
Thus $b_j=\int_{\partial T}e^{zq}(P_j\,dy-Q_j\,dx)$ is the actual boundary
forcing. No choice of a homogeneous solution normalizes this column.

The critical points satisfy $4x^3+1=0$, $y=0$, and their critical values
$c_i=3x_i/4$ are the simple roots of
\[
 c^3+\frac{27}{256}=0.
\]
They have six distinct ordered differences. A nontrivial equality among
three distinct values would make one the midpoint of the other two;
since their sum is zero this would force a zero critical value.

For the spectral projector onto the $c_i$-eigenline of $C$,
\[
 \Pi_i=\frac13\left(I+\frac C{c_i}+\frac{C^2}{c_i^2}\right),
 \qquad \operatorname{tr}(\Pi_iD_0)=-1,
\]
because $\operatorname{tr}(CD_0)=\operatorname{tr}(C^2D_0)=0$ and
$\operatorname{tr}(D_0)=-3$. Lemma~\ref{lem:formal} therefore gives the
three formal exponents $-1$ at infinity.

\subsection{Direct irreducibility}
\begin{lemma}\label{lem:rank-three-irred}
The differential module of \eqref{eq:rank-three-system} is irreducible over
$\C(z)$, and its homogeneous differential Galois group is $\SL_3$.
\end{lemma}
\begin{proof}
A rational invariant line for the solution connection would be generated
by a primitive polynomial vector $v(z)$, whose entries have no common
zero. Write its scalar connection as $r(z)$, so
$v'+rv=Av$. At an ordinary finite point one entry of $v$ is nonzero, hence
$r$ has no pole there; at zero it has at most a simple pole. Using an entry
of maximal degree shows $r=O(1)$ at infinity. Thus $r=c+\lambda/z$.
A corresponding solution is $e^{cz}z^\lambda v(z)$.

At zero $v(0)\ne0$, so $\lambda\in\{-3/4,-1,-5/4\}$.
Let $d=\deg v$. Comparison of the leading and next coefficients at infinity,
or the formal diagonalization above, gives $\lambda+d=-1$.
With $d$ a nonnegative integer the only possibility is $\lambda=-1$, $d=0$.
But the $-1$ eigenspace of $D_0$ is the middle coordinate line, and $C$
does not preserve it. There is no such invariant line.

For the dual system $-A^T$, the residue eigenvalues are $3/4,1,5/4$ and
the formal exponents are all $1$. The same comparison forces
$\lambda=1$, $d=0$, but the middle line is not preserved by $-C^T$ either.
Thus there is no invariant line in the dual. A proper submodule in rank
three has rank one or produces a rank-one quotient; both have been excluded.
This proves irreducibility, independently of any assertion about the
punctures of an ordinary fibre.

Proposition~\ref{prop:SL} now gives $G\supseteq\SL_3$. Since
$\operatorname{tr}A=-3/z$, a determinant solution is $z^{-3}\in F$,
so $G\subseteq\SL_3$ as well.
\end{proof}

\subsection{The triangle and its boundary}
The unique global real minimum is $(-4^{-1/3},0)$.
Since $1/2<4^{-1/3}<3/4$, it is strictly inside $T$: the three bounding
lines are
\[
 y=x/2-1/2,\qquad y=-3x-1/2,\qquad y=4x+3.
\]
The minimum is unique and the boundary compact, so (E) holds strictly.
Lemma~\ref{lem:extremum} supplies actual detection.

For a quartic $p=x^4+Ax^2+Bx+C_0$, let $u_1,u_2,u_3$ be its critical
values with multiplicity. Multiplication by $p$ in $k[x]/(p')$, or Newton
identities, gives
\begin{equation}\label{eq:quartic-face-invariant}
 \sum_{i\ne j}(u_i-u_j)^2
 =6\operatorname{tr}(m_p^2)-2\operatorname{tr}(m_p)^2
 =\frac{A(A^3-27B^2)}4.
\end{equation}
On an edge $y=mx+b_0$, take $A=m^2$, $B=1+2mb_0$. The three values of
\eqref{eq:quartic-face-invariant}, in the order of the lines above, are
\[
 -\frac{431}{1024},\qquad \frac{2673}{4},\qquad -51116.
\]
For the interior cubic critical-value polynomial the same ordered-difference
square sum is zero. An edge has at most six ordered critical differences.
Containing the six distinct interior differences would force equality of
the two sets, without repetitions, and equality of their square sums.
This is impossible, so (F) holds on each edge, whether or not its own
critical values repeat.

\begin{proof}[Proof of Theorem~\ref{thm:noncoprime}]
Apply Theorem~\ref{thm:criterion} using Lemma~\ref{lem:rank-three-irred},
Proposition~\ref{prop:faces}, and the extremum detector. This gives functional
independence. The actual combined system has coefficients in $k[z,z^{-1}]$
and $E$-function coordinates. Applying Beukers' theorem separately to the
boundary and combined vectors, exactly as in the proof of
Theorem~\ref{thm:main}(iii), gives independence at every $\xi\ne0$.
Specialized Laurent reduction and Stokes give the exactness equivalence.
\end{proof}

This is an explicit noncoprime extension, not a theorem for all noncoprime
weighted phases. The calculations are reproduced by the comparison and
factorial-moment verification script.

\section{Scope, dependencies, and verification}\label{sec:scope}
The normal-form theorem is algebraic and the polynomial boundary-system
construction allows arbitrary polynomial phases. Linear comparison requires
irreducibility and actual detection; for the coprime weighted class, (M)
and one of (S),(S$^*$),(E) suffice. Full independence needs the additional
root and boundary hypotheses of Theorem~\ref{thm:main}. Finite root separation
replaces the older arithmetic hypothesis (Q); Proposition~\ref{prop:root-open}
proves its nonempty Zariski-open locus in the full weighted family, without
claiming generic real-chain detection. The noncoprime rank-three application
uses a separate direct irreducibility proof. Its scope is not a universal
noncoprime theorem.
All boundary fields are attached to the finitely many fixed faces and
endpoints of the chain. Replacing them by the field of all compact
polynomial-line periods is not an asserted extension. The two polygons in \cref{thm:two-polygons} share a phase and a boundary
field generated by all seven edges. General multichain or multiblock formal
completeness remains open. Numerical independence is a statement after
specializing the parameter; it is not injectivity of evaluation on the
unspecialized algebra containing $z-\xi$.

\paragraph{External inputs.}
The geometric proof uses Broughton \cite[Definition~3.1, Theorem~1.2,
pp.~229--231]{Br} and the Picard--Lefschetz, distinguished-basis,
connectedness, and nondegeneracy statements in
\cite[\S1.3; \S2.1; Theorem~3.3; pp.~100, 411]{AGV}.
The needed perturbation and compatible-transport arguments are included
in Proposition~\ref{prop:geometry}. Polynomial relative exactness uses
\cite[Definitions~1.3--1.4, Theorem~1.5]{Bonnet}.
Ordinary Picard--Vessiot theory and its tensor equivalence use
\cite[Theorem~1.5.2]{Singer}, and the complete reducibility in the actual
criterion uses \cite[Proposition~15.15, Corollary~22.43]{MilneAG}.
The general finiteness assertion uses the explicitly identified
Proposition~9.1 of Sabbah \cite{Sabbah}.
Linear specialization uses \cite[Theorem~3.2]{Beukers}; full independence
uses \cite[Theorem~1.1]{Beukers} separately for the boundary and combined
vectors. Neither Wasow's formal simplification
nor a general formal-normal-form theorem is needed: the relevant
simple-spectrum and lattice statements are proved in the text.

\paragraph{Computational verification.}
The repository contains the retained exact elliptic-amplitude certificate,
the rank-six polynomial/resultant/Frobenius/Sturm certificate, and exact
checks of the formal recursion and six formal powers. Additional exact tests
verify the strict (R)-versus-(Q) example, the rank-three Stokes identities and
three edge spectra, and the characteristic-five application formulas. The rank-six
geometric inequalities are certified on whole rational intervals.
These tests verify finite calculations, not the general monodromy or
Galois proofs. Compilation, regression tests, and AI-assisted audits are
not independent specialist refereeing or formal verification.

\paragraph{December 2026 revision.} Corollary~\ref{cor:selected-measures} and
Theorem~\ref{thm:elliptic-heights} add effective selected-value measures and
an explicit elliptic application. OpenAI Codex assisted with the proofs,
second proof audit, and executable certificates for these additions.
OpenAI Codex also developed the rank-six two-polygon proof and its
exact geometry and residue checks in this revision.
\paragraph{AI assistance and responsibility.}
OpenAI ChatGPT and Anthropic Claude were used for proof exploration,
drafting, symbolic checks, and adversarial review. They are not authors.
The authors are responsible for the statements, proofs, citations, and
remaining errors.

\appendix
\section{Proof and certificates for the elliptic measure}\label{app:elliptic}
We prove Theorem~\ref{thm:elliptic-heights}. The notation $D$ in this appendix,
when used as an integer, denotes the auxiliary degree of the Pad\'e construction.
\subsection{The finite lattice certificate}\label{app:finite}

Through height 1,000 the enclosed verifier checks 2,002,000 pairs up to sign, with an exact enclosure for the two moments. Apart from the two signed minimizers, it checks the stronger constant \(11901/10^6>|M_1(1)|\). For the rest, take consecutive windows \([l,u]\), starting at \(l=1001\), with \(u=\min(2(l-1),10^{100})\) and next \(l=u+1\). The verifier uses rational Taylor sums \(s_i\) through order 270. Since \(|q|\le3\), the area is 1 and \(|x|\le1/2\), the common absolute error is at most \(t=2\cdot3^{271}/271!\).

For an integer scale \(S=2^ku^3\) in the saved witness, set \(a_i=\operatorname{round}(Ss_i)\) and \(d=\max_i|Ss_i-a_i|+St\). A counterexample in this window would give a nonzero vector in the lattice
\[
 (h_1,h_2,Sh_0+a_0h_1+a_1h_2)
\]
of squared norm at most \(R=2u^2+(2ud+S(11901/10^6)/\lfloor\sqrt{l^5}\rfloor)^2\).
For each saved basis the verifier checks lattice membership of its three rows and determinant of absolute value \(S\), hence equality of lattices. If \(g_j\) is the leading Gram determinant of the first \(j\) rows, \(g_0=1\), every nonzero lattice vector has squared norm at least \(\min_j g_j/g_{j-1}\), by projecting at its last nonzero basis coefficient. Across the 323 windows the least ratio of this lower bound to \(R\) exceeds \(2.00104\). These inequalities certify the full height intervals. Basis reduction serves only to find the witnesses.

\subsection{A closed system for the actual integrals}\label{app:system}
Put \(p(x)=-x^3+x^2+2x+1/4\), \(P_i=\int_{-1/2}^{1/2}x^i e^{zp(x)}dx\),
\(Q_0=\int_{-1}^1 e^{z(y^2-11/8)}dy\), \(E_b=e^{11z/8}\), \(E_a=e^{-3z/8}\), and \(U=(E_b-E_a)/z\) with its removable value at zero. Use the column
\[
 F=(1,M_0,M_1,P_0,P_1,Q_0,E_b,U)^{\mathsf t},\quad
 F(0)=(1,1,-1/6,1,0,2,1,7/4)^{\mathsf t}.
\]
It satisfies \(F'=(C+B/z)F\). The table gives the rows as linear forms.
\[
\begin{array}{c|l|l}
 & (CF)_i &(BF)_i\\ \hline
1&0&0\\
M_0&2M_1&-5M_0/6+P_0/2-P_1/3+Q_0/6\\
M_1&2M_0&-7M_1/6-14P_0/9+5P_1/18+7Q_0/12+U/9\\
P_0&17P_0/36+14P_1/9-5U/18&-P_0/3+E_b/3\\
P_1&28P_0/27+163P_1/108-41U/108&P_0/9-2P_1/3-E_b/9\\
Q_0&-11Q_0/8-U&-Q_0/2+E_b\\
E_b&11E_b/8&0\\
U&-3U/8&7E_b/4-U
\end{array}
\]
For example, integration of \((x^j e^{zp(x)})'\) gives
\(3zP_{j+2}=2z(P_{j+1}+P_j)+jP_{j-1}-2^{-j}E_b+(-1/2)^jE_a\).
Together with the two oriented Stokes identities of Section~\ref{sec:elliptic-example}, this verifies the first moment rows and both \(P_i\) rows. The \(Q_0\) row uses integration of \((ye^{z(y^2-11/8)})'\). The symbolic verifier checks all eight identities. A separate calculation integrates the eight columns directly through order 151 in two finite fields, as described below.

Write \(F=\sum A_n z^n/n!\). We may use \(\|A_n\|_\infty\le8^{n+1}\) and a common denominator through order \(n\) at most \(2^{40(n+1)}\). Indeed \(u=1/2-x,\ y=uv\) gives \(8q=11-18u-12u^2+8u^3+8u^2v^2\) with Jacobian \(u\), \(u\in[0,1]\), \(v\in[-1,1]\). The faces give polynomials with the same denominator 8 and degree at most 3 in each integration variable. The normalized coefficients of \(U\) are \(((11/8)^{n+1}-(-3/8)^{n+1})/(n+1)\). A simultaneous denominator divides
\[
 2\cdot8^{n+1}\operatorname{lcm}(1,\ldots,3n+5)^2 .
\]
The elementary estimate \(\operatorname{lcm}(1,\ldots,m)\le 8^m\) gives the asserted bound. The absolute bound follows directly on the three compact integration domains and from the two exponentials.

The spectrum of \(B\) is \(0,0,-1,-1/2,-1/3,-2/3,-5/6,-7/6\).
The simple spectrum of \(C\) has characteristic polynomial
\[
 y(y^2-4)(8y-11)(8y+3)(8y+11)(432y^2-856y-389)/221184 .
\]
In an eigenbasis of \(C\), the diagonal of \(B\) has multiset
\(0,0,-1,-1,-1,-1/2,-1/2,-1/2\). For \(p_s(y)=\det(yI-C-sB)\)
the code checks \(-(\partial_s p_s)_{s=0}/p_0'\) at all eight roots.
These data control rational invariant subspaces at both ends of the line.

\subsection{Bounding the degree of every required subspace}\label{app:degree}
In the CFR construction take two rows of eight variables \(t^{(i)}\).
Let \(V_j\) be the homogeneous polynomials of total degree \(j\) in them and
\(W=V_D\oplus V_{D-1}^{\,2}\). In the monomial basis the matrices on these spaces come from sums of copies of the original linear action on individual tensor factors, with the adjoint sign or transpose as appropriate. The differential matrix still has the form \(C_*+B_*/z\).

\paragraph{Degree lemma.}
For an invariant \(k\)-plane over \(\overline{\Q}(z)\) in such a space, the primitive polynomial Pl\"ucker coordinates have degree at most \(13kD/6\). For the original rank-eight system and its dual use \(D=1\).

In the exterior power let \(w=\sum_{j=0}^N w_jz^j\) be the primitive polynomial vector spanning this line, in a convention in which
\(w'=(C_*+B_*/z)w+g w\). Primitivity implies some coordinate is nonzero at each finite point, so \(g\) is regular there except possibly for a simple pole at zero. A coordinate of largest degree shows that \(g\) is bounded at infinity. Thus \(g=-\lambda+\mu/z\). The equation at zero makes \(-\mu\) an eigenvalue of \(B_*\); tensor and exterior weights give \(|\mu|\le7kD/6\). At infinity \(w_N\) belongs to the \(\lambda\)-eigenspace of the semisimple \(C_*\).
Projection of the next coefficient gives
\[
 (N-\mu)w_N=\Pi_\lambda B_*w_N .
\]
In the tensor eigenbasis, changing one factor off-diagonally changes its \(C\)-eigenvalue and hence changes the total weight. The action preserves each of the two copies of the eight-dimensional representation. At a repeated total weight, a change in a single factor can preserve the weight only if its original eigenvalue is preserved; the original eigenvalues are simple. Consequently the weight-preserving part of \(B_*\) is diagonal, with sums of at most \(kD\) of the diagonal entries from Appendix~\ref{app:system}, up to sign. This assertion passes to symmetric powers, their direct sums and exterior powers. Thus \(|N-\mu|\le kD\), proving the lemma, including \(N=0\).

\paragraph{Checking the input independence.}
The space of rational-function relations on \(F\) is a stable annihilator. If it were nonzero its rank would be at most 7. In a nonzero pivot chart, multiplying the normalized graph by one Pl\"ucker coordinate gives a nonzero polynomial relation of degree at most \(13\cdot7/6<16\). The ordinary Taylor recurrence \((nI-B)[z^n]F=C[z^{n-1}]F\) gives the \(152\times152\) table of \([z^n](z^j F_i)\), \(0\le n<152,\ 0\le j\le18\). Its rank modulo 1009 is 152, with all required pivots of \(nI-B\) invertible. An independent check expands $(8q)^n$ in $u,v^2$, integrates termwise using $\int_0^1u^jdu=1/(j+1)$ and $\int_{-1}^1v^{2j}dv=2/(2j+1)$, and computes the faces by the same rule, with $v=1$ on a slanted edge. After division by $8^n n!$ the tableau (columns ordered by $i$, then $j$) has determinant $230\bmod 1009$ and $509\bmod 1013$. All integration denominators are smaller than either prime. This excludes such a relation, including after extending constants by rational Taylor linear algebra. Independence of \(1,M_0(1),M_1(1)\) follows from Corollary~\ref{thm:intro-elliptic}. The system on Appendix~\ref{app:system} already has the CFR form, with no nonzero finite singularities.

\paragraph{Finite dimensions.}
Choose the analytic margins \(\delta=\eta=1/64\).
The Hilbert-function estimate in \cite{EffectiveCFR}, ``Uniform computation and quantitative dependence,'' with 16 variables and tolerance \(\delta/2\), gives a degree \(2\le D\le 8(17)^2(128)^2=37{,}879{,}808\).
At this degree the canonical quotient submodule has ranks \(r,e\) with \(3-\delta\le r/e\le3\), by slow growth, maximality and the slope--fibre inequality. The raw rank \(w=\rank W\le3(D+1)^{16}<2^{420}\). All graph degrees below are at most \(L=3wD\).

\subsection{Rational equations for the canonical module}\label{app:rank}
Write \(\phi'=-\phi(C+B/z)\), \(\phi(1)=I\), and let \(c\) have the two selector rows for \(M_0,M_1\). Write \(O_j\) for the rational-function kernel of polynomial evaluation at \(t=c\phi(z)\) in degree \(j\); use the saturated polynomial lattice when taking fibres. Then \(T=O_D\oplus O_{D-1}^{\,2}\). We need size bounds for some rational polynomial bases of \(W/T\) and its selected submodule.

\paragraph{A finite identity test.}
For monomials of degree at most \(s\) in the eight functions \(F_i\), use the direct sum of the monomial systems, of total dimension \(m\le(s+1)^8\). The coefficient numerator in the original frame has degree at most 1 over denominator \(z\), and the absolute residue eigenvalues are at most \(2s\). For an expression in these monomials with coefficient polynomials of degree at most \(b\), it is enough to test Taylor coefficients at zero through
\[
 J(b,m,s)=(b+1)m+2m^2+2sm+5 .
\]
Indeed the order of a nonzero single remainder is bounded by the one-point multiplicity lemma of \cite{EffectiveCFR}, with its simple-pole spectral constant \( \max(2,1+d\binom m2+\lfloor V\rfloor)\), \(d\le1,\ V\le2sm\). At an ordinary centre with numerator degree at most 1 and denominator degree at most 1 use the same bound with \(s=0\), from the ordinary-point case \(R=\kappa=0\) of that lemma. Both bounds apply to polynomial coefficients over \(\C\) and allow functional dependence among the monomials.

The degree lemma implies that polynomial vectors of degree \(\le L\) in each orbit kernel span it over \(\Q(z)\). Their coefficients solve a rational linear system obtained by testing the single horizontal evaluation at the ordinary centre \(1\), through \(J(L,\dim V_j,0)\) in \(z-1\). The initial evaluation on monomials is rational. Taking the kernel and extracting independent columns therefore constructs polynomial generators of the rational-function space. The same equations serve over \(\overline{\Q}\).

\paragraph{Computing the rank condition without a height bound for relations at one.}
For any invariant lift \(T\subseteq U'\subseteq W\), consider the map modulo \(O_D\)
\[
 \Phi_F(P)=P_0+\sum_{i=1}^2 P_i\,\bigl(t^{(i)} F(z)\bigr).
\]
Here \(t^{(i)} F(z)\) denotes a row times a column, multiplied by \(P_i\).
The orbit kernels form a homogeneous ideal, and \(t^{(i)}F\) is horizontal for the polynomial connection since \(\phi F=F(1)\). Thus the induced analytic map is horizontal on a disk about 1. In horizontal bases of the invariant source and target it is constant. Its generic rank on \(U'/T\) equals the rank at 1, precisely \(e(U')\) by the matrix description in \cite{EffectiveCFR}. In particular that rank can be tested by analytic identities at zero after denominators have been cleared.

Choose pivot rows giving a graph \([I;P/d]\) regular at 1, with \(d(1)=1\). For the graph matrix \(G\), connection \(\partial+A\), and pivot rows \(I\), impose \(G'+AG=G(AG)_I\) and \(v=Gv_I\) for generators of \(T\), clearing denominators and equating coefficients. Append a basis of \(O_D\) to the columns \(\Phi_F(d[I;P/d])\). If \(h=\rank O_D\), all minors of order \(h+e+1\) must vanish identically and one of order \(h+e\) must survive. Each minor is polynomial in the \(F_i\) of degree at most \(w\), with polynomial coefficients in \(z\) and the graph variables. Use \(J\) to turn the identities into rational polynomial equations; choose one nonzero jet of a surviving minor and adjoin its inverse as a variable. Empty minor lists impose no equations. This gives the actual rank stratum on the selected chart.

\subsection{A height bound for the unique rational graph}\label{app:height}
Take the actual maximum of \(r/e\), then the largest \(r\) at that slope. Maximality and the uniqueness and descent theorem of \cite{EffectiveCFR} apply to invariant modules over \(\overline{\Q}(z)\). Fix a chart regular at 1 for the unique lift. Restrict the degree of the common denominator to its actual minimum in this chart, retaining \(d(1)=1\); the Pl\"ucker bound still applies to the numerators after cancellation. Fix any surviving jet as on Appendix~\ref{app:rank}. Every algebraic point of the resulting rational polynomial system describes the same normalized graph. Its coefficients are rational: the normalized graph is unique, the least common denominator is unique up to a scalar, and normalization fixes that scalar. The inverse variable is then also unique. The bounds below hold for every possible choice of degree, ranks, pivot chart and surviving jet, so none of these choices must be determined numerically. One can fix the degree, pivot, ranks, denominator degree and jet attained by the canonical module before bounding coordinates. Uniqueness is needed only on this fixed nonempty stratum. In particular an arbitrary rational point of an arbitrary chart need not satisfy the height estimate.

\paragraph{Singleton coefficient lemma.}
Suppose a nonempty affine system over \(\Q\), after integer clearing, has at most \(x\) variables and equations, degree at most \(x\), and integer coefficients of modulus at most \(x\), where \(x\ge 2^{4096}\). If a coordinate has the same rational value \(b\) at all algebraic points, both its reduced numerator and its denominator are smaller than \(E_{48}(x)\), where \(E_0(x)=x,\ E_{i+1}(x)=2^{E_i(x)}\).

To see this, append \(X_i-t=0\) over \(\Q(t)\). The augmented system is inconsistent over its algebraic closure: over \(\overline{\Q}\) the original ideal has \(X_i-b\) in its radical, hence a power in its ideal, and this identity survives the field extension. Ignore identically zero equations. Cube the equations to avoid the degree-two exception in Koll\'ar's effective Nullstellensatz \cite[Thm.~1.5, Cor.~1.9]{KollarSharp}; constant equations are immediate. The theorem gives an identity for 1 of total degree at most \(K=(4x+4)^{2x+2}\). Equivalently, solve a Macaulay linear system over \(\Q(t)\) with monomial multipliers of degrees at most \(K-\deg_X f_i\) for the cubed equations \(f_i\). Choose independent columns spanning the right-hand side and restrict to an invertible row minor. Since the whole linear system is consistent, the solution on these columns solves every row. Its nonsingular pivot determinant \(q(t)\) clears a solution by Cramer's rule, giving a polynomial identity with left side \(q(t)\). Substitution of a genuine solution at \(t=b\) yields \(q(b)=0\). After integer clearing and removing powers of \(t\), the rational root theorem bounds numerator and denominator by the largest coefficient of this determinant; \(b=0\) needs no test. The matrix dimension is at most \((x+3)(K+2)^{x+1}\); the polynomial coefficients in \(t\) have degree at most three after cubing the appended equation. Expanding the determinant and clearing denominators fits the arithmetic bound on Appendix~\ref{app:budget}. This bounds a coordinate by the input to elimination, without bounding rational points on a positive-dimensional variety.

\paragraph{Constructing frames.}
For each orbit space choose independent polynomial generator columns. Over \(\Q[z]\), triangularize their matrix by unimodular row operations. The inverse change of frame sends the leading coordinate subspace to the saturation of their rational-function span. Its complementary columns give polynomial quotient coordinates. Do this for \(O_D,O_{D-1}\), use their direct sum for \(T\), and repeat for the columns of the selected lift in \(W/T\). This provides polynomial representatives \(\mathcal C_1,\ldots,\mathcal C_r\) for the selected quotient submodule in \(W\).

All gauges are unimodular at zero. For the operator \(z\nabla\) the extra gauge derivative vanishes there. On the invariant subquotient the residue eigenvalues are therefore among those of the raw system, in absolute value \(\le 2D\). Let \(d_*\ge1\) bound the numerator degree over \(z\) of the selected connection. For the multiplicity and integer-budget interfaces of \cite{EffectiveCFR} take
\[
 c_1=2+(d_*+1)r^2+2Dr .
\]
The simple-pole spectral estimate gives this bound; if zero is ordinary, its ordinary-point estimate also lies below it. Clearing the selected numerator coefficients and the rational \(\beta_\kappa(\mathcal C_i)(1)\) gives \(d_B,d_\beta\), respectively.

\subsection{An analytic estimate that bypasses evaluation of a small minor}\label{app:analytic}
In polynomial quotient coordinates let \(\Psi\) be the matrix of \(\Phi_F\) on the selected basis and \(\Delta\) a nonzero \(e\times e\) minor. We may choose a minor nonzero at 1, since the fibre rank is \(e\). All following estimates hold uniformly for any such choice. Entries and cofactors are polynomials in \(z,F_0,\ldots,F_7\) over \(\Q\). Let \(a=\ord_0\Delta\), bounded by \(J\) on Appendix~\ref{app:rank} with its polynomial degree in \(z\) and the system of all monomials of degrees at most \(e\). Choose integers \(C_\Delta,D_\Delta\ge1\) bounding the absolute divided coefficients by \(C_\Delta^{n+1}\) and their simultaneous denominator through order \(n\) by \(D_\Delta^{n+1}\). For \(g=z^{-a}\Delta\) use
\[
 b=(a!D_\Delta^{a+1})^{-1}\le|g(0)|,\qquad
 B_0=C_\Delta 3^{4C_\Delta}\ge\sup_{|z|\le4}|g(z)|.
\]
The second assertion follows on the outer circle and then by the maximum principle.

Jensen's formula on radius 4 bounds the number of zeros in \(|z|<3\), counted with multiplicity, by \(N=\lceil 4B_0/b+4\rceil\); use \(\log(4/3)>1/4\) and a limiting circle for boundary zeros. Divide \(g\) by the radius-three Blaschke factors \(3(z-\zeta)/(9-\bar\zeta z)\) for these zeros. The resulting zero-free function \(G\) has \(\sup_{|z|\le3}|G|\le B_0\) and \(|G(0)|\ge b\). Harnack's inequality on radius 3 for \(\log(B_0/|G|)\) gives \(|G|\ge b^3/B_0^2\) on \(|z|\le3/2\).

Choose \(\rho\in[1/4,1/2]\) at distance at least \(1/(16(N+1))\) from every number \(|1-\zeta|\); the excluded intervals have total length less than \(1/8\). On \(|z-1|=\rho\) each factor has magnitude at least \(1/(80(N+1))\), and \(|z|\ge1/2\). It follows that
\[
 |\Delta(z)|\ \ge\ L_0=2^{-a}b^3B_0^{-2}(80(N+1))^{-N}
 \qquad (|z-1|=\rho).
\]
The adjugate identity in \cite{EffectiveCFR} writes \(\Delta Y_c(P)\) as a sum of \(e^2\) products of a small Pad\'e remainder, a cofactor and a basis pairing. The inequality on this circle, where division is legitimate, therefore bounds \(Y_c(P)\) there. This function is holomorphic on the full disk, including zeros of \(\Delta\); the maximum principle gives the same upper bound throughout \(|z-1|\le1/4\). The estimate at zero in that identity gives \(c_2=a+2D\), since the normalized adjoint at its simple pole has generalized order at least \(-2\) in every entry by the residue spectrum.

Use \(r_0=1/4\). On \(|z-1|\le1/2\) bound entries of \(\phi\) by \(3^{\lceil\|C\|+\;2\|B\|\rceil+1}\) using compatible matrix norms (either take the row-sum norm throughout or enlarge both norms to their entrywise sums). Evaluating the polynomial lifts at \(t=c\phi\) gives \(B_C\) bounding the \(\beta_\kappa(\mathcal C_i)\); their sum weighted by \(\theta\) gives \(B_Y\), using \(|M_i(1)|\le 8\cdot3^8\). Use \(B_\alpha\) to bound the cofactors on that disk. If \(C_E\ge1\) bounds both sizes and common denominators of the selected \(\Psi\) entries in divided powers, the admissible integer constants, rounded upwards, are
\[
 C_0=(4C_E^2)^{r^2},\quad C_1=4C_E,\quad A_1=9rB_C,\quad
 A_2=\left\lceil 2e^2L_0^{-1}B_\alpha B_Y r C_E3^{4C_E}\right\rceil .
\]
These follow from the tail estimate in \cite{EffectiveCFR} and the circle argument above.

\subsection{Checking the size of the symbolic computation}\label{app:budget}
Use \(x_0=2^{4096}<T_5\). A block replaces the current size bound \(x\) by \(E_{48}(x)\). Size includes dimensions, term counts, degrees, and absolute numerators and denominators, with zero represented by \(0/1\). The following accounting allows independent worst cases in the same operation. Each item in a row can use a fresh block up to the indicated allowance, and independent choices in the same step share the maximum bound.
\begin{center}\small
\begin{tabular}{p{.74\linewidth}r}
\toprule Construction & Blocks allowed\\\midrule
Degree, monomial frames, raw matrices, graph degree & 3\\
Orbit jets, kernel and independent columns, saturated frames for both orbit degrees & 6\\
Lift graph variables, invariance, rank minors, finite jet equations, inverse and integer clearing & 6\\
Singleton elimination, reduced rational graph and polynomial representatives & 4\\
Image in the quotient, its saturation, frames, connection, and fibre denominators & 6\\
Reduction entries, minors, cofactors, degree and multiplicity tests, arithmetic bounds & 6\\
Circle estimates, adjoint norms, \(c_1,c_2,C_0,C_1,A_1,A_2\) & 6\\
Parameter thresholds, final exponent of 2 & 3\\\midrule
Total & 40\\\bottomrule
\end{tabular}
\end{center}
\paragraph{Arithmetic cost per block.}
At most \(E_{16}(x)\) field operations on rationals of height \(\le x\) give heights at most \((2x)^{2^{2E_{16}(x)}}<E_{20}(x)\), since each operation raises the current maximum \(u\) to at most \(2u^2\). Here are explicit bounds for the operation counts used in the table.

\begin{itemize}[leftmargin=1.2em,itemsep=3pt]
\item In a polynomial or Taylor block, dimensions of the initial arrays, indices and degrees are \(\le x\). Graph variables number at most \(2(w+1)^2(L+1)\). A rank minor has at most \(w!\) terms, degree in the graph variables \(\le2w\), degree in \(F\) at most \(w\), and degree in \(z\) at most \(w\) times the maximum column degree. There are at most \(2^{4w}\) minors for the concatenated matrix. With incoming degrees \(\le x\), the order \(J\) is less than \((10x)^{25}\) even after these degree products. Dense polynomials in \(v\) variables through individual degree \(d\) have at most \((d+1)^v\) slots. Convolution of arrays of length at most \(l\) uses at most \(3l^2\) rational operations. Taylor recurrences use linear solves or convolution at each order. Gaussian elimination on a side \(n\) uses at most \(10(n+1)^3\) operations. These bounds, including all minors and all coefficients, are below \(E_{16}(x)\). For the Macaulay determinant, its side \(s\le(x+3)(K+2)^{x+1}<E_3(x)\) gives at most \(s!\) products of \(s\) univariate polynomials of degree three. Integer clearing can multiply all coefficient denominators. The resulting operation count is also below \(E_{16}(x)\).
\item A saturation on side at most \(x\) takes at most \(2x^2\) pairwise row reductions and swaps. With current degree bound \(v\), two-polynomial extended Euclid supplies a determinant-one transformation whose entries and inverse have degree at most \(v+1\). Track the same operations on the change of basis and its inverse. After all pairs their degrees are at most \((x+1)3^{2x^2+1}\). Each pair uses at most \(v+2\) divisions of degrees \(\le (2v+2)^2\) in extended Euclid and dense row operations of the same degree bound. Schoolbook arithmetic again takes less than \(E_{16}(x)\).
\item For an expanded polynomial in \(z,F\) use the product of its coefficient denominators \(q\), coefficient absolute sum \(S\ge1\), and degrees \(p,s\) in \(z,F\). A common denominator bound is \(q(2^{40})^s\), and a growth bound is \(\lceil S\rceil 2^p 8^{s+1}\max(1,8s)\). Indeed the multinomial convolution for \(s\) factors is bounded by \(8^s(8s)^n\); multiplication by \(z^j\) contributes at most \(n^j\le2^{jn}\) in divided powers. For a family share \(q\) across all entries. On a fixed disk use the coefficient sum and the degree, or \(C3^{4C}\) for a growth bound \(C\). The displayed formulas for \(b,B_0,N,L_0^{-1}\) use \(a!\le\max(1,a)^a\) and fewer than twelve successive products, powers or reciprocals after their inputs are formed. For \(u\ge x_0\), a power of two numbers bounded by \(u\) is \(<E_2(u)\); these evaluations fit one \(E_{48}\) block. The threshold products on Appendix~\ref{app:endgame} obey the same estimate with the indicated three blocks.
\end{itemize}

\subsection{Passing from Pad\'e forms to all heights}\label{app:endgame}
Write \(\lambda=r/e\), \(Q=128(e+1)\), \(\alpha=\lambda-1/Q\),
\(f=1-1/\operatorname{den}(\alpha)\), and \(c'=ec_2+c_1\).
In the explicit-threshold proposition of \cite{EffectiveCFR} the height and error slack exponents are at least \(3\delta/8\) and \(\delta/4=1/256\), respectively. With \(R=4d_B\), define \(G_H,G_E\) below and take the ceiling in the definition of \(M_*\)
\begin{align*}
 G_H&=d_\beta A_1 R C_0^Q,&
 G_E&=d_\beta A_2 R C_0^Q(3C_1)^r,\\
 M_*&=\max\left\{300,\frac{c_1+c_2-2}{\alpha-2},
        \frac{8(c'-1+ef)}{\delta},G_H^{256},G_E^{256}\right\}.
\end{align*}
Here \(\alpha>2\) and all entries are rational. For every integer \(M\ge M_*\), put \(X_M=M^M\).
The forms and parameter propositions of \cite{EffectiveCFR} give integer vectors spanning \(\Q^3\) with heights at most \(X_M^{1+\delta}\) and scalar products with \(\theta=(1,M_0(1),M_1(1))\) of absolute value at most \(X_M^{-(2-2\delta)}\). Their hypotheses use the maximal-slope module, its target fibre, and the constant bounds established above.

Put \(a_0=1-3\delta=61/64\), \(b_0=2(1+\delta)=65/32\). Use the least \(M\ge M_*\) with \(X_M^{a_0}\ge8H\). Choose two of the spanning rows giving nonzero integral determinant with \(h\). Replace the first column by the scalar products with \(\theta\). Each normalized \(2\times2\) minor has absolute determinant at most 2. Expanding the three terms gives
\[
 1\le 2|\Lambda|X_M^{b_0}+4H X_M^{-a_0},\qquad
 |\Lambda|\ge 1/(4X_M^{b_0}).
\]
For \(M=M_*\) this gives a constant \(1/(4M_*^{\lceil b_0 M_*\rceil})\) even before multiplying by \(H^{-5/2}\).
For \(M>M_*\), \(X_M\le X_{M-1}^{1+\eta}\): for \(M\ge 300\) the mean value bound for \(x\log x\) gives
\[
 \frac{M\log M}{(M-1)\log(M-1)}-1
 \le\frac{1+\log M}{(M-1)\log(M-1)}\le\frac4{M-1}<\frac1{64}.
\]
Minimality at \(M-1\) gives
\[
 |\Lambda|>\frac1{4(8H)^\gamma},\qquad
 \gamma=(1+\eta)b_0/a_0=4225/1952<5/2 .
\]
Thus \(2^{-10}\) is sufficient in this second case. In the first, let \(K_*=3+\lceil b_0M_*\rceil\lceil\log_2 M_*\rceil\); one may replace the logarithmic ceiling by \(M_*\) in the size budget. Appendix~\ref{app:budget} gives \(K_*<E_{48\cdot40}(x_0)<T_{1925}<T_{2000}\). Consequently both cases give Theorem~\ref{thm:elliptic-heights}. For \(H\ge T_{2000}\) we have \(X_{M_*}^{a_0}<2^{K_*}<T_{1926}<H\), so only the second case applies. Since \(\gamma<9/4\), \(H^{5/2-\gamma}>10>4\cdot8^\gamma(11901/10^6)\) for these heights. Thus the normalized form exceeds \(11901/10^6\) on this explicit tail. Any improvement on the height-one minimum must occur at \(10^{100}<H<T_{2000}\).

\paragraph{Reproduction.} In the source deposit, run
\texttt{verify\_elliptic.py}, \texttt{height\_windows.py} and \texttt{direct\_rank.py}
in \texttt{anc/scripts/elliptic\_measures/} with Python~3 and SymPy.
The lattice bases are bundled. Their verification uses rational and integer
arithmetic. The tower estimate uses the proved size bounds above.

\end{document}